\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.95in,centering,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage{tikz}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\cP}{\mathcal P}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\ind}{\mathbf 1}

\definecolor{oce}{RGB}{0,91,102}
\definecolor{rust}{RGB}{158,68,24}
\hypersetup{pdfauthor={Yuto Manaka},pdftitle={What a single risk bound reveals about sequential sampling and estimation}}
\newcommand{\eps}{\varepsilon}
\newcommand{\co}{\operatorname{conv}}
\newcommand{\R}{\mathbb R}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\cA}{\mathcal A}

\newcommand{\cF}{\mathcal F}
\newcommand{\Tref}{T^0}
\definecolor{vio}{RGB}{84,65,145}
\title[What a single risk bound reveals]{What a single risk bound reveals\\
about sequential sampling and estimation}
\author{Yuto Manaka}
\date{}
\begin{document}
\begin{abstract}
What can near-optimal estimation of a single mean vector tell us
about the stopped experiment and the estimate itself?

We consider independent observations with a common law on a standard
Borel space, under a uniform bound $B>1$ on the expected sample
size. The model consists of all laws or all laws absolutely continuous
with respect to a fixed probability measure. We allow the worst
mean squared error to exceed the minimax risk by $\varepsilon$.

Suppose the range is finite and lies on its smallest enclosing
sphere of positive radius. Let $d$ be the codimension, in the affine
span, of the smallest face of the convex hull containing the center.
Put $m=\lceil B\rceil$. We obtain the sharp order
$\varepsilon^{\,2^{-\min(d,j)}}$ with three different choices of
$j$. Recovery of the reference experiment uses $m-1$, mean squared
deviation of an estimate in the convex hull uses $m$, and the
largest risk improvement at a single law uses $m+1$.

For a distribution function under integrated squared error with
Lebesgue weight, the three exponents at $B=2$ are $1/2,1/4,1/8$.

For spherical ranges we characterize linear recovery at every budget.
When $1<B\le2$, the only recovery exponents in finite dimension
are $1/2$ and $1$. For each $\alpha$ between $1/2$ and $1$ we
construct a compact range in a separable Hilbert space realizing
the exponents $\alpha^{m-1},\alpha^m,\alpha^{m+1}$ at every budget
$B>1$.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
An inspector measures the breaking strength of each specimen.
In one study the inspector reports the proportion that fail a
standard. In another the customer specifies four thresholds and
asks for the proportion at or below each one. The same measurement now
places the specimen in one of five ordered grades. The inspector
can afford two measurements on average and may use the first
measurement to decide whether to take another.

Suppose the worst sum of mean squared errors is within $\eps$ of
the smallest possible value. What can a second investigator recover
from the record? With one threshold the probability of failing to
recover the reference sample is at most a constant times $\eps$
\cite[Theorem~2.3]{Manaka}. With four thresholds it can be as
large as a constant times $\sqrt{\eps}$. The loss of precision
occurs even if the second investigator knows the sampling rule
and has access to the actual strengths.

Reproducing the estimate poses a different question. Even when the
inspector always takes exactly two measurements, the mean squared
distance from the reference estimate can be of order $\eps^{1/4}$.
At a particular population law the inspector can improve on the
reference risk by order $\eps^{1/8}$. Why do the three exponents
differ, and what determines how far apart they can be?

Let $L$ denote the number of measurements and $Z_L$ the sum of the
observed vectors after centering and scaling. The reference
experiment chooses its length independently, using the adjacent
integers with mean $B$. Its estimator has the form $T^0_L=Z_L/(L+c)$
with $c$ determined by the budget. We evaluate this same formula
at the length actually observed under any competing design. For the
experiment we measure discrepancies between laws, including the
probability of failure in exact simulation.

\subsection{Three different lengths}
Put $m=\lceil B\rceil$. The decision to take observation $m$ uses at
most $m-1$ measurements. An estimate at length $m$ can use all $m$.
In its risk, the cross term with the unknown mean acts like one more
independent observation. Each distinction can affect the best
possible exponent. The table gives worst cases over procedures
satisfying the risk bound and reporting a probability vector, up
to positive factors for fixed $B$.

\begin{center}
\small
\begin{tabular}{@{}lccc@{}}
\toprule
Five grades, cumulative loss & $1<B\le2$ & $2<B\le3$ & $3<B$\\
\midrule
Error in recovering the experiment & $\eps^{1/2}$ & $\eps^{1/4}$ & $\eps^{1/8}$\\
Squared deviation of probability estimates & $\eps^{1/4}$ & $\eps^{1/8}$ & $\eps^{1/8}$\\
Largest pointwise gain in risk & $\eps^{1/8}$ & $\eps^{1/8}$ & $\eps^{1/8}$\\
\bottomrule
\end{tabular}
\end{center}
The three interior grades have zero weight in the distribution
representing the center of the smallest enclosing ball. Each
additional such grade can take one square root of the previous bound.
Section~\ref{sec:ordered} explains why three iterations suffice.

The zero weights are a limiting case. Suppose the investigator
also assigns weight $u$ to the sum of squared errors in the individual
cell probabilities. With three grades, the worst recovery error
is of order
\begin{equation}\label{eq:teaser}
                  \frac{\eps}{u+\sqrt{\eps}},\qquad 0\le u\le1 .
\end{equation}
A positive but small weight can therefore leave the order unchanged.
With more grades the transitions can occur at several scales.

\subsection{From finite grades to an entire distribution}
The first column of the table also applies when the laboratory
reports the entire distribution function on $[0,1]$ under integrated
squared error with Lebesgue weight. Beyond that column the exponents
keep halving with each increase of $m$. The two examples have the
same mechanism. For a finite range, remove the directions used by
distributions representing the center. The dimension that remains
counts how often the exponent can be halved. For an entire
distribution function disjoint intervals supply arbitrarily many
directions. The distinction is visible even if every sampling law
must have a density.

The following guide distinguishes the different uniformities in
the results.
\begin{itemize}
\item Theorem~\ref{thm:rank} covers every fixed finite spherical
range. Theorems~\ref{thm:main} and~\ref{thm:moment} give uniform
bounds when specified weights and distances move. We prove these
uniform results first, then prove the general finite classification
in Section~\ref{sec:rankproof}.
\item Theorems~\ref{thm:boundaryD} and~\ref{thm:boundaryT} resolve
the limits on both sides of an integer. A nearly absent sample
length can be unimportant for tests and decisive for exact simulation.
\item Theorem~\ref{thm:hilbert} allows arbitrary bounded images
of positive radius. Corollary~\ref{cor:nogap} gives an exact
criterion for vanishing errors. Theorem~\ref{thm:cdf} treats
distribution functions.
\item Theorems~\ref{thm:radius} and~\ref{thm:spectrum} classify
experimental errors for $1<B\le2$ by the shape of a convex set. Corollary~\ref{cor:twopowers}
explains why intermediate powers require infinite dimension.
Theorems~\ref{thm:linear} and~\ref{thm:iter} characterize the
linear case and construct families of rates at every budget.
\end{itemize}

\subsection{Relation to earlier work}
Hodges and Lehmann \cite[Problem 5 and Section 3]{HL}
proved that the fixed-length minimax estimator of a Bernoulli
probability remains minimax under an integer bound on expected
length. Their conclusion permits unbounded stopping times.
Dykstra \cite[Lemmas 2.1--2.3 and Theorem 2.1]{Dykstra}
established a fixed-sample minimax rule for vector means on compact
sets using a distribution of maximum variance and a Dirichlet
process prior. In our normalization the maximum variance equals
one and a distribution attaining it represents the center.
For the relation between maximum variance and smallest enclosing
balls see also Lim and McCann \cite[Theorem 1]{LM}.
Wilczy\'nski \cite[Theorem 1]{Wil} and Jokiel-Rokita
\cite[Theorem 1]{JR} studied prediction with a known random
sample size. For the average of $M$ independent future vectors the
prediction risk is the estimation risk plus the one-observation
variance divided by $M$. The additional term vanishes uniformly as
$M$ increases. These results anticipate the reference calculation.
For distribution functions, see Phadia \cite{Phadia},
Dykstra \cite[p.~178]{Dykstra} and the bivariate treatment of
Po\l ocza\'nski and Wilczy\'nski \cite{PW}. In particular the
fixed-length shrinkage rule in \eqref{eq:cdfref} at integer $B$
is classical. Our question concerns the full set of near-minimax
procedures when the length may depend on the data.

Greenshtein and Torgersen \cite{GT} related sufficiency between
stopped experiments to the ordering of their expected lengths.
For one event probability, \cite[Theorems 2.3 and 2.4]{Manaka}
gives linear recovery from near-minimax risk and sharp constants
for $0<B\le2$, including the factors $1/w$ and $1/(1-w)$ for
$1<B<2$. Our two-point case recovers the orders after rescaling.
We study how additional directions change the exponents.
In \cite{Intervals} the Bernoulli experiment is fixed and requiring
one confidence interval can cost power. Here we use tests to compare
experiments, with no interval constraint.

Sturm's error bounds for linear matrix inequalities \cite{Sturm}
also involve $\eps^{2^{-d}}$. There $d$ measures singularity.
Here it is a face codimension truncated at a length specific to
each statistical question. The conditions on $sF(s)$ in
\eqref{eq:spectrum} express quasiconcavity in interpolation theory
\cite[Section 2]{RT}. We realize the resulting orders with one
fixed spherical range.

We use conjugate priors of the type studied by Diaconis and
Ylvisaker \cite{DY}. A centered prior can miss every sample
containing a given grade. We mix perturbations of the prior
to control those samples. For the converse we correct the estimate
on successive prefixes, starting with the empty one. Each reduction
in risk pays for the next correction. The upper bounds allow
unbounded stopping times.

{\small\tableofcontents}

\section{The experiment and the three bounds}\label{sec:main}
\subsection{Sampling}
Let $\cP$ be all laws on a standard Borel space $E$, or all laws
absolutely continuous with respect to a fixed probability $\mu$ on
$E$. Partition $E$ into $N$ measurable cells, nonempty in the first
model and of positive $\mu$-measure in the second. Write $i(x)$ for
the cell of $x$. The observations $Y_1,Y_2,\ldots$ are independent
with common law $P\in\cP$. A design $D$ selects a stopping time $L\ge0$
using a random seed $W\sim\eta$ in a standard Borel space,
independent of the observations. The decision whether $L\le l$ uses
only $W,Y_1,\ldots,Y_l$. We impose the uniform budget constraint
\begin{equation}\label{eq:budget}
               \sup_{P\in\cP}\E_P L\le B,\qquad 1<B<\infty .
\end{equation}
The budget implies almost sure stopping under every $P$.
The record is $(W,L,Y_1,\ldots,Y_L)$. Include all randomization for estimation in the seed,
so that the estimate is a measurable function of the record.
All rules and simulation kernels are independent of $P$.

The target is $\theta(P)=\E_P z(Y)$, where $z$ takes a unit vector
$z_i$ on cell $i$ in a real Hilbert space. Work in the finite span of
these vectors. Suppose a probability vector $\nu$ satisfies
\begin{equation}\label{eq:center}
             \sum_i\nu_i z_i=0,\qquad \|z_i\|=1 .
\end{equation}
Zero is the center of the smallest enclosing ball, since
$\sum_i\nu_i\|z_i-a\|^2=1+\|a\|^2$. The weights $\nu_i$ describe
the geometry. The unknown probabilities $p_i=P\{i(Y)=i\}$ vary freely.

Let $m=\lceil B\rceil$, $r=m-1$, $w=B-r$ and $\omega_r=1-w$, $\omega_m=w$, with
$\omega_l=0$ elsewhere. The reference design $D_*$ draws
$L_*\sim\omega$ independently of the observations. It suffices to use
a Bernoulli seed with success probability $w$, choosing $m$ on success
and $r$ otherwise. Define $c>0$ and $\mathcal V_B$ by
\begin{equation}\label{eq:c}
 \E\frac{c^2-L_*}{(L_*+c)^2}=0,\qquad \mathcal V_B=\E\frac{L_*}{(L_*+c)^2}.
\end{equation}
The first expression increases strictly from a negative value to one
as $c$ increases from zero to infinity. In particular
$\sqrt r\le c\le\sqrt m$, by evaluating it at the two endpoints.
At integer budgets $L_*=B$, $c=\sqrt B$, $\mathcal V_B=(1+\sqrt B)^{-2}$.
Write
\[
 Z_l=\sum_{k=1}^l z(Y_k),\qquad \Tref_l=\frac{Z_l}{l+c},\qquad
 R_P(D,T)=\E_P\|T-\theta(P)\|^2 .
\]
Write $R(D)=\inf_T\sup_P R_P(D,T)$ for the minimax risk
of a design. The infimum allows fresh randomization.
Let $\cA_\eps$ consist of pairs $(D,T)$ satisfying
\eqref{eq:budget} and $\sup_P R_P(D,T)\le \mathcal V_B+\eps$, with $T$ a
possibly randomized estimate based on the record. Write
$\cA_\eps^{\rm hull}$ for the subclass with $T\in\co\{z_i\}$.

\smallskip\noindent
\emph{Relation to the binary model.}
For a nontrivial event $A$ put $p=P(A)$,
$X_i=\ind_A(Y_i)$ and $S_l=\sum_{i=1}^l X_i$ as in
\cite{Manaka,Intervals}. With $z(y)=2\ind_A(y)-1$ we obtain
\[
 Z_l=2S_l-l,\qquad
 \frac{1+\Tref_l}{2}=\frac{S_l+c/2}{l+c},\qquad
 \mathcal V_B=4V_B .
\]
Here $V_B$ is the minimax risk for estimating $p$ in
\cite[Theorem~2.3]{Manaka}. Our normalized target is $2p-1$,
so the excess risk also scales by four. When $1<B<2$, our $w$
is the reference probability $w_0=B-1$ of taking two observations
in \cite[Section~2]{Intervals}.

\subsection{Seven comparisons}\label{sub:metrics}
Let $Q_P^D$ be the record law and $H_P^D$ its image on multisets,
retaining length and multiplicities. Total variation is the supremum
of absolute differences of event probabilities. Put
\begin{align*}
 \lambda(D,D')&=\sup_P\TV(H_P^D,H_P^{D'}),\\
 \delta(D,D')&=\inf_K\sup_P\TV(Q_P^D K,Q_P^{D'}),\\
 \delta_2(D,D')&=\sup_{0\le f\le1}\inf_{0\le g\le1}
     \sup_P |Q_P^{D'} f-Q_P^D g|.
\end{align*}
The kernel $K$ goes from $D$ to $D'$. The functions $f,g$ are
measurable randomized tests on the respective records.

For exact extraction, a randomized rule on $D$ returns a flag and
an output. For fixed $s\in[0,1]$ the measure of successful outputs
must be $s Q_P^{D_*}$ for every $P$. The failure output can be taken to be a length and an ordered
sample, with no extra seed. Section~\ref{sec:record} explains how to restore the order and seed. Let $t_{\rm ext}(D)$ be one minus the supremum of $s$. For
$t_{\rm rev}(D)$ we also require a common kernel from the flagged
output back to $Q_P^D$, using only the reference record on success.
This is the reversible version of extraction. As in the
decomposition problem of \cite[Definition~2.2]{Manaka}, the reverse
kernel acts on both branches together. Our notation specifies the
failure carrier explicitly.
The seven errors are $\lambda$, both directions of $\delta$ and of
$\delta_2$, and $t_{\rm ext},t_{\rm rev}$ for extraction from $D$.
We have $\delta_2\le\delta$ by composing a test with a kernel and
$\delta(D,D_*)\le t_{\rm ext}(D)\le t_{\rm rev}(D)$ by filling failures arbitrarily.

\subsection{A classification for every fixed finite configuration}\label{sec:clas}
Let $A$ be the set of cells that can receive positive weight in
\emph{some} representation \eqref{eq:center}. Define
\[
 H_0=\operatorname{span}\{z_i:i\in A\},\qquad
 \Pi=\operatorname{proj}_{H_0^\perp},\qquad
 d=\dim\operatorname{span}\{\Pi z_i:1\le i\le N\}.
\]
Equivalently $d$ is the codimension, in the affine span of the
configuration, of the smallest face of its convex hull containing
zero. Indeed a common representation positive on all of $A$ is
obtained by averaging witnesses. Thus zero is in the relative
interior of their hull. Any segment in the full hull whose interior
meets that smaller hull can be used in a representation of zero,
by continuing from the meeting point through zero within the
smaller hull. Both endpoints therefore belong to the smaller
hull. Every face containing zero must include all of $A$.
Write
\[
 d(y)=\dim\operatorname{span}\{\Pi z_i:i\text{ occurs in }y\},
 \qquad t_j=\eps^{\,1/2^{\min(j,d)}}\quad(j\ge0).
\]
For the empty word the rank is zero.

\begin{theorem}[Sharp exponents from the center face]\label{thm:rank}
Assume only \eqref{eq:budget} and \eqref{eq:center}, with the
configuration fixed. The minimax risk is $\mathcal V_B$. For $0<\eps\le1/4$
the following are the orders of the suprema over $\cA_\eps$,
with constants depending on the configuration and $B$.
\begin{center}
\begin{tabular}{@{}lc@{}}
\toprule
Discrepancy & Order\\
\midrule
Each of the seven experimental errors & $t_{m-1}$\\
$\sup_P\E_P\|T-\Tref_L\|^2$ for estimates in the closed unit ball & $t_m$\\
$\sup_P(\mathcal V_B-R_P(D,T))$ & $t_{m+1}$\\
$\sup_P\E_P\|T-\Tref_L\|^2$ without an output constraint & $t_{m+1}$\\
\bottomrule
\end{tabular}
\end{center}
The first three orders persist with estimates in the convex hull.
At zero excess all four discrepancies vanish. With
$\sup_P\|T\|_{L^q(P)}\le R$, $2\le q\le\infty$ and $R\ge1$,
the last order becomes
\begin{equation}\label{eq:rankmom}
 t_m+\min\{t_{m+1},\,R^2 t_{m-1}^{\,1-2/q}\},
\end{equation}
uniformly in $R$ with constants allowed to depend on $q$.
Here and below the $L^q$ norm includes the seed.
\end{theorem}

The lower bounds for the estimate in the hull and for the gain
hold even if the sampling design is fixed at $D_*$. The first row
is linear in $\eps$ precisely when the center is in the relative
interior of the full hull. All three exponents are distinct
precisely when $d\ge m+1$. In this last case and for fixed $R$,
the exponent in \eqref{eq:rankmom} is $2^{-(m+1)}$ through
$q=8/3$, then $2^{-(m-1)}(1-2/q)$ up to $q=4$, then $2^{-m}$.
These two moment thresholds are independent of $m$.

For example, take orthonormal $e_0,e_1,e_2,e_3$ and the five points
\[
       \pm e_0,\quad e_1,\quad e_2,\quad (e_1+e_2)/\sqrt2.
\]
Only the antipodal pair can occur in a center representation.
The three remaining labels have rank two. Replacing the last
point by $e_3$ changes the rank to three without changing the
number of labels or the center weights. At $B=2$ the first two
orders stay $\sqrt\eps,\eps^{1/4}$, while the order of the gain
changes from $\eps^{1/4}$ to $\eps^{1/8}$. In
Section~\ref{sec:rankproof} we prove the theorem using a prior
on the actual span and corrections based on determinants.

\subsection{Uniformity when the geometry changes}
The constants in Theorem~\ref{thm:rank} can deteriorate as the
configuration changes. For the next two theorems we use a different
description to track such changes explicitly.\label{sec:geom}
Choose a nonempty base set $I$ with $\nu_l\ge\rho>0$ for $l\in I$.
Assign each cell to a group $j(i)\in\{0,\ldots,J\}$, with the base
cells in group zero. Suppose
\begin{equation}\label{eq:geom}
 z_i=\sum_{l\in I}\alpha_{il}z_l+\beta_i b_{j(i)},\quad
 \sum_l\alpha_{il}=1,\quad \sum_l|\alpha_{il}|\le H .
\end{equation}
For base cells use the corresponding unit rows of $\alpha$.
In group zero take $\beta_i=0$, $b_0=0$. In each positive
group $j$ assume $\beta_*\le\beta_i\le1$ for a fixed $\beta_*>0$,
with $\beta_{i_j}=1$ for a representative $i_j$. Write
\[
 \tau_j=\sum_{i:j(i)=j}\nu_i\beta_i,\qquad
 0\le d_j\le1,\qquad \|b_j\|\le H d_j .
\]
For matching lower bounds assume that whenever $d_j>0$ there is
a vector $v_j$ with
\begin{equation}\label{eq:dual}
 \|v_j\|\le M/d_j,\qquad
 \ip{v_j}{z_i}=\beta_i\ind_{\{j(i)=j\}}-\tau_j
                     \quad\text{for all }i.
\end{equation}
Thus $d_j$ measures the scale at which a linear contrast
distinguishes group $j$. The cells outside the base need not have affinely independent images.
One may give each nonbase cell its own group with $d_j=1$ and
$b_j=z_{i_j}-z_o$ for a base cell $o$. The upper bounds then always
apply. The lower bounds require control of the contrasts.

For $0<x\le1$ define
\begin{equation}\label{eq:F}
 F_j(x)=\max\{x,\min(d_j\sqrt{x},x/\tau_j)\},\qquad F_j(0)=0 ,
\end{equation}
with $x/0=+\infty$. For subsets of the positive groups define
\begin{equation}\label{eq:rec}
 A_\varnothing=\eps,\qquad
 A_S=\max_{j\in S} F_j(A_{S\setminus\{j\}}),\qquad
 A^{[k]}=\max_{|S|\le k} A_S .
\end{equation}
The maps are nondecreasing and dominate the identity, so $A_S$
is nondecreasing under inclusion. The recursion chooses the order
of the groups as well as their number. It uses each group at most
once. The two terms inside the minimum will arise from the squared
norm and the bias cost of a correction in \eqref{eq:active}.

\begin{theorem}[Three sharp bounds]\label{thm:main}
Under \eqref{eq:center}, \eqref{eq:geom} and \eqref{eq:dual}, the minimax risk over
all designs is $\mathcal V_B$, attained by $(D_*,\Tref_{L_*})$.
For $0<\eps\le1/4$ the following equivalences hold.
\begin{align}
 \sup_{(D,T)\in\cA_\eps^{\rm hull}}\Delta(D,D_*)
  &\asymp A^{[m-1]} &&\text{for each of the seven errors},\label{eq:resultD}\\
 \sup_{(D,T)\in\cA_\eps^{\rm hull}}\sup_P\E_P\|T-\Tref_L\|^2
  &\asymp A^{[m]},\label{eq:resultT}\\
 \sup_{(D,T)\in\cA_\eps^{\rm hull}}\sup_P (\mathcal V_B-R_P(D,T))
  &\asymp A^{[m+1]},\label{eq:resultR}\\
 \sup_{(D,T)\in\cA_\eps}\sup_P\E_P\|T-\Tref_L\|^2
  &\asymp A^{[m+1]}.\label{eq:resultU}
\end{align}
The constants depend only on $B,N,\rho,H,\beta_*,M$.
All upper bounds hold without \eqref{eq:dual}. The first and
third lines also hold with $\cA_\eps$ in place of $\cA_\eps^{\rm hull}$.
The second holds as well for estimates in the closed unit ball.
At $\eps=0$ all these suprema are zero.
\end{theorem}

Here $\lesssim$ denotes an inequality up to such a constant and
$\asymp$ denotes both inequalities. The case $\eps=0$ follows
from the positive bounds by continuity and the reference procedure.
In particular an optimal estimator must equal $\Tref_L$ almost
surely under every $P$, even with no output constraint.
Constants need not be uniform as $B$ crosses an integer.

\begin{theorem}[Output moments]\label{thm:moment}
Under the hypotheses of Theorem~\ref{thm:main}, let
$2\le q\le\infty$ and $R\ge1$. Impose the further restriction
$\sup_P(\E_P\|T\|^q)^{1/q}\le R$ on $\cA_\eps$, with the essential
supremum convention at infinity. The worst $\sup_P\E_P\|T-\Tref_L\|^2$
is of order
\begin{equation}\label{eq:interp}
 A^{[m]}+\min\{A^{[m+1]},\, R^2(A^{[m-1]})^{1-2/q}\} .
\end{equation}
For $0<\eps\le1/4$ the constants may depend on $q$ and are independent
of $R$ and $\eps$. The upper bound holds without \eqref{eq:dual}.
\end{theorem}

\smallskip\noindent
\emph{Why the lower bound needs more than \eqref{eq:geom}.}
Take the four base points $\pm e_1,\pm e_2$ in that order, each
with weight $1/4$, and add $z_5=(e_1+e_2)/\sqrt2$ with zero weight.
Use a single positive group for point 5 with $d_1=\beta_5=1$,
$b_1=0$ and
\[
 \alpha_5=(1/2,(1-\sqrt2)/2,1/\sqrt2,0).
\]
These entries sum to one and represent $z_5$.
No linear contrast can vanish on all four base points and take
value one at $z_5$. The recursion gives $A^{[k]}=\sqrt\eps$ for
$k\ge1$. But giving point 5 mass $1/8$ and subtracting
$\alpha_{5l}/8$ from base mass $l$ gives a strictly positive
center representation. Thus $d=0$ in Theorem~\ref{thm:rank}
and all four orders in Theorem~\ref{thm:main} are linear, as is
the moment bound for any fixed $q,R$. The recursion without a
matching contrast can strictly overestimate the worst errors.

\section{Ordered categories and moving distances}\label{sec:ordered}

\subsection{Equal distance scales}
If $d_j=1$ for every $j$, process up to $k$ smallest weights
in increasing order, starting at $\eps$. This yields $A^{[k]}$.
Indeed, with weights $0<a\le b\le1$, taking $a$ first gives
\[
 \min\{x^{1/4},\sqrt{x/a},\sqrt{x}/b,x/(ab)\}.
\]
Both middle terms are at least $\sqrt{x/b}$, a term in the
reverse order. Adjacent exchanges prove the claim, with zero
weights included by continuity. Decreasing a weight cannot
decrease the answer. In particular $s$ zero weights and remaining
weights bounded away from zero give
\begin{equation}\label{eq:exponent}
             A^{[k]}\asymp \eps^{\,2^{-\min(k,s)}} .
\end{equation}
If there is only one variable weight $\tau$, the update lies
between $\eps/(\tau+\sqrt\eps)$ and twice that value.

\subsection{A probability vector with two loss components}
Consider $K\ge3$ ordered categories. Require the estimate
$\widehat p$ to be a probability vector. Write $a_i=\widehat p_i-p_i$
and use the loss
\begin{equation}\label{eq:cdf}
  \ell_u=\sum_{k=1}^{K-1}\left(\sum_{i=1}^k a_i\right)^2
                  +u\sum_{i=1}^K a_i^2,\qquad 0\le u\le1 .
\end{equation}
Embed category $i$ as $x_i=((\ind_{\{i\le k\}})_{k<K},\sqrt u\,e_i)$.
The squared distances are $|i-l|+2u\ind_{\{i\ne l\}}$. Define
\begin{equation}\label{eq:weights}
 t=\frac{2u}{1+2u+\sqrt{1+4u}},\qquad
 \nu_i=\frac{(1-t)(t^{i-1}+t^{K-i})}{2(1-t^K)}
\end{equation}
using $0^0=1$. The weights sum to one. With
$H_i=\sum_l\nu_l\|x_i-x_l\|^2$, direct subtraction gives
\[
 H_{i+1}-H_i=2\sum_{l\le i}\nu_l-1-2u(\nu_{i+1}-\nu_i).
\]
This difference is constant because
$(1+2u)\nu_i=u(\nu_{i-1}+\nu_{i+1})$ at interior indices.
Symmetry makes the constant zero. Since
$H_i=\|x_i-o\|^2+\sum_l\nu_l\|x_l-o\|^2$ for $o=\sum_i\nu_i x_i$,
all vertices lie on the same sphere of radius $R_0$ about $o$.
The weighted squared-distance identity in Section~\ref{sec:main}
proves minimality of the radius. Half the endpoint distance bounds
$R_0$ below and the maximum vertex norm bounds it above.

Normalize by $z_i=(x_i-o)/R_0$. Take the endpoints as base cells
and give each interior category a separate group with $d_i=1$.
In the cumulative coordinates, the difference of coordinate $i$
and coordinate $i-1$, multiplied by $R_0$, gives
$\ind_{\{l=i\}}-\nu_i$ at $z_l$. This verifies \eqref{eq:dual}.
The cumulative coordinates recover the probabilities uniquely,
so the convex hull is precisely the allowable output set.
Let $N_i(l)$ count the first $l$ observations in category $i$.
The reference estimate in the original coordinates is
\[
             \widehat p_i^{\,0}(l)=\frac{N_i(l)+c\nu_i}{l+c}.
\]
Indeed these probabilities sum to one, and weighting the $z_i$ by
them gives $\Tref_l$ by \eqref{eq:center}. With $L_*$ this estimate
has risk $R_0^2\mathcal V_B$ under every law, which is also the minimax value.
An excess of $\eps$ in the original units becomes $\eps/R_0^2$.
For fixed $K$ this rescaling affects only constants in \eqref{eq:rec},
since $F_j(ax)\le aF_j(x)$ for $a\ge1$, $ax\le1$.

For fixed $K$, \eqref{eq:weights} gives
$\nu_i\asymp_K u^{\min(i-1,K-i)}$. At $u=0$ this proves the table
in the introduction by \eqref{eq:exponent}. For $K=3$,
$\nu_2=u/(1+3u)$ and $R_0^2=(1+2u)^2/[2(1+3u)]$, proving
\eqref{eq:teaser}. For $K=4$ and $u=\eps^b$ with $b\ge0$, the first two updates
give exponents
\begin{equation}\label{eq:four}
 \max(1-b,1/2),\qquad
 \max(1-2b,(1-b)/2,1/4).
\end{equation}
Here an exponent $a$ means order $\eps^a$. For $K=5$, start with
the central weight of order $u^2$, then use the two weights of
order $u$. The three exponents in Figure~\ref{fig:rates} are
\[
 \max(1-2b,1/2),\quad \max(1-3b,1/4),\quad
 \max(1-4b,(1-3b)/2,1/8).
\]
For instance, the third exponent takes its middle expression
for $1/5<b<1/4$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=11.6cm,y=4.4cm, font=\small]
\foreach \y/\lab in {0/0,.125/{1/8},.25/{1/4},.5/{1/2},.75/{3/4},1/1}{
\draw[black!13] (0,\y)--(1,\y);
\node[anchor=east] at (-.008,\y) {$\lab$};}
\foreach \x/\lab in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}{
\draw[black!13] (\x,0)--(\x,1);
\node[anchor=north,inner xsep=0pt] at (\x,-.012) {$\lab$};}
\draw[black!13] (.2,0)--(.2,1);
\node[anchor=north east,inner xsep=0pt] at (.196,-.012) {$1/5$};
\draw[black!65] (0,1.03)--(0,0)--(1,0);
\draw[oce,very thick] (0,1)--(.25,.5)--(1,.5);
\draw[rust,very thick,dashed] (0,1)--(.25,.25)--(1,.25);
\draw[vio,very thick,densely dotted] (0,1)--(.2,.2)--(.25,.125)--(1,.125);
\node[anchor=west,oce] at (.37,.574) {Experiment};
\node[anchor=west,rust] at (.37,.331) {Squared deviation};
\node[anchor=west,vio] at (.37,.181) {Pointwise gain};
\node[anchor=west] at (0,1.098) {Exponent $a$ in $\eps^a$};
\node[anchor=east] at (1,-.19) {Weight exponent $b$ in $u=\eps^b$};
\end{tikzpicture}
\caption{Five ordered categories and $1<B\le2$. A smaller exponent
means a larger worst-case error or gain at small $\eps$.}
\label{fig:rates}
\end{figure}

\subsection{When directions approach the base}
The numbers $d_j$ have an effect even with one group. For
$0<d\le1/2$, $0\le\tau\le1/4$, take the three unit vectors in the
plane with second coordinates $-\tau d,-\tau d,(1-\tau)d$,
respectively. The first coordinates of the two base points are
$\pm a$, $a=\sqrt{1-\tau^2d^2}$, and the third is
$b=\sqrt{1-(1-\tau)^2d^2}$. Give the third mass $\tau$ and the
first two masses $(1-\tau\mp\tau b/a)/2$. The latter are at least
$1/4$. Projecting the third point onto the base line leaves a
residual $(0,d)$ and the contrast is $(0,1/d)$. Thus the sharp
answer is
\[
           \max\{\eps,\min(d\sqrt\eps,\eps/\tau)\}.
\]
At $\tau=0$ the answer returns to linear order for $d\le\sqrt\eps$
even though the center weight is exactly zero.

Unequal distances can also invalidate sorting by weight.
Let $t=\eps=2^{-24n}$ for a positive integer $n$, $d_1=1/2$,
$d_2=t^{1/3}$ and $(\tau_1,\tau_2)=(0,t)$. Use the four points
\[
 (\pm a,0,-td_2),\qquad (b_1,d_1,-td_2),\qquad
 (b_2,0,(1-t)d_2),
\]
where $a^2=1-t^2d_2^2$, $b_1^2=a^2-d_1^2$ and
$b_2^2=1-(1-t)^2d_2^2$, with positive roots. Give the last two
points masses $0,t$ and the first two $(1-t\mp tb_2/a)/2$.
The base masses are at least $1/4$. The projections on the base
line lie on its segment, and division of the second and third
coordinates by $d_1,d_2$ gives the two required contrasts. Thus the
geometric constants are uniform. Direct substitution gives
\[
 F_2(F_1(t))=2^{-12n-1},\qquad F_1(F_2(t))=2^{-10n-1}.
\]
The larger value exceeds the result of increasing weight order
by a factor $t^{-1/12}$. At $B=2$ this affects the sharp bound
on squared estimation error relative to the reference.

\section{Conjugate priors on the cell probabilities}\label{sec:prior}
Fix any admissible conditional law $Q_i$ on each cell. Work first
with $P_p=\sum_i p_i Q_i$ for $p$ on the probability simplex.
All bounds will be uniform in the $Q_i$. Write
$\theta(p)=\sum p_i z_i$ and $\mathcal W(p)=1-\|\theta(p)\|^2$.
At fixed length $n$ the risk of $T_n^0$ is
\[
 \frac{n \mathcal W(p)+c^2\|\theta(p)\|^2}{(n+c)^2}.
\]
Thus \eqref{eq:c} makes the reference risk identically $\mathcal V_B$.

\subsection{Coordinates and perturbations}
Fix $o\in I$ and set
\[
 f_i=((\alpha_{il})_{l\in I\setminus\{o\}},\beta_i e_{j(i)}),
 \qquad z_i=z_o+\mathsf L f_i .
\]
Here the last block is zero for group zero. The linear map $\mathsf L$
has columns $z_l-z_o$ and $b_j$.
The auxiliary coordinates need not be recoverable from $z_i$.

Let $h_j>0$ with $\sum h_j\le h_0$, a sufficiently small constant.
Add mass $h_j$ to representative $i_j$ and subtract
$\sum_j h_j\alpha_{i_j l}$ from base cell $l$. The new probabilities
$\nu_i(h)$ sum to one and each base mass is at least $\rho/2$.
With $a=\sum_i\nu_i(h)f_i$,
\begin{equation}\label{eq:tilt}
 \vartheta_h=z_o+\mathsf L a=\sum_j h_j b_j,\qquad
 \|\vartheta_h\|\le H\sum_j d_j h_j\le1/2,\qquad
 \mu_j(h)=\tau_j+h_j .
\end{equation}
The $\mu_j(h)$ are the last coordinates of $a$.
For a vector $v$ indexed by groups write $v(S)=\prod_{j\in S}v_j$,
including $v(\varnothing)=1$. Write $S(y)$ for the set of positive
groups occurring in a cell word $y$.

First draw $q$ uniformly from the simplex region $q_i\ge1/(2N)$.
Given $q$, draw $\xi=(\zeta,s)\in\R^{|I|-1+J}$ with density
\begin{equation}\label{eq:prior}
 \pi_h(\xi\mid q)\propto e^{c\ip{a}{\xi}}Z^{-c},\qquad
 Z=\sum_i q_i e^{\psi_i},\qquad
 \psi_i=\ip{f_i}{\xi},\qquad p_i=q_i e^{\psi_i}/Z .
\end{equation}
The variability of $q$ will allow us to evaluate polynomials on
the entire probability simplex. Denote joint expectations by $\E_h$.

\begin{lemma}[Probabilities of words]\label{lem:word}
The prior is proper. For any prescribed cell word $y$ of length
at most $m+1$, its probability in a potential i.i.d.\ sequence,
even conditional on $q$, satisfies
\begin{equation}\label{eq:predict}
                  \PP_h(y\mid q)\asymp\mu(h)(S(y)).
\end{equation}
Repeated visits to a group contribute one factor.
\end{lemma}
\begin{proof}
Write $M_\xi=\max_i\psi_i\ge0$ since $\psi_o=0$. We have
$Z\asymp e^{M_\xi}$. After multiplication by the likelihood of
$y$, the unnormalized density is comparable to $\exp(-G)$, where
\[
 G=c\sum_i\nu_i(h)(M_\xi-\psi_i)+\sum_{i\in y}(M_\xi-\psi_i).
\]
The last sum counts multiplicity. The base terms control $M_\xi$
and $\|\zeta\|_\infty$ since the base scores are zero and the
coordinates of $\zeta$. The representative scores imply
$(s_j)_+\le M_\xi+H\|\zeta\|_\infty$. For each cell of group $j>0$,
$\beta_i(-s_j)_+\le M_\xi-\psi_i+H\|\zeta\|_\infty$.
Taking the weighted sums and using $\beta_i\ge\beta_*$ in visited
groups gives
\[
 G\gtrsim\|\zeta\|_\infty+\sum_j(s_j)_+
       +\sum_j\big(\mu_j(h)+\ind_{\{j\in S(y)\}}\big)(-s_j)_+ .
\]
Integration bounds the integral above by a constant times
$\prod_{j\notin S(y)}\mu_j(h)^{-1}$. For the reverse bound take
$\|\zeta\|_\infty\le1$, $-1\le s_j\le0$ in visited groups and
$-1/\mu_j(h)\le s_j\le0$ elsewhere. On this box $M_\xi$ is bounded,
the weighted negative scores are bounded since their coefficients
are $\mu_j(h)$, and all visited scores are bounded. The box volume
gives the lower bound. Division by the empty-word integral proves
\eqref{eq:predict}.
\end{proof}

\begin{lemma}[Posterior identities]\label{lem:post}
For the stopped record $\mathcal R$, the following identities
hold almost surely on $\{L=n\}$ under the joint prior and sampling law.
\begin{equation}\label{eq:post}
 b=\E_h(\theta\mid\mathcal R)=\frac{Z_n+c\vartheta_h}{n+c},
 \qquad
 \E_h(\|\theta-b\|^2\mid\mathcal R)
       =\frac{\E_h(\mathcal W\mid\mathcal R)}{n+c}.
\end{equation}
The same formulas hold for a fixed potential prefix.
\end{lemma}
\begin{proof}
Given the labels, the conditional observations and the seed give
no additional parameter factor. At fixed $q$ the posterior density
$\varphi$ has log gradient
$ca+\sum_{i\in y}f_i-(n+c)\sum_i p_i f_i$.
Integrate its gradient and apply $\mathsf L$ to obtain the first
identity. Integrate the divergence of
$\mathsf L^*(\theta-b)\varphi$ for the second. Indeed,
$\operatorname{div}(\mathsf L^*\theta)=
\operatorname{tr}(\mathsf L\operatorname{Cov}_p(f)\mathsf L^*)=\mathcal W$
and the log gradient contributes $-(n+c)\|\theta-b\|^2$.
For each positive $h$ the empty-word bound in Lemma~\ref{lem:word}
gives exponential decay and every finite likelihood is bounded by
one. All boundary integrals therefore vanish. The expressions
survive integration over $q$ since $b$ is independent of $q$.
The calculation applies at each finite length and $L$ is finite
almost surely by \eqref{eq:budget}.
\end{proof}

\subsection{Access to faces of the simplex}
Let $\cF_S$ be the face supported on group zero and groups in $S$.

\begin{lemma}[A polynomial bound on a face]\label{lem:face}
For any polynomial $D\ge0$ on the simplex of degree at most $m+1$,
\begin{equation}\label{eq:face}
             \E_h[\mathcal W D]\gtrsim\mu(h)(S)\sup_{\cF_S} D .
\end{equation}
\end{lemma}
\begin{proof}
Enlarge $S$ to $S'$ by including all groups with
$\tau_j\ge\beta_* /(4N)$. This costs at most a constant factor
in the product. The omitted center mass is at most $1/4$, so the
normalized restriction of $\nu$ to $\cF_{S'}$ has mean of norm at
most $1/3$.

Restrict $\xi$ to the box used in Lemma~\ref{lem:word} with
$S'$ in place of the visited groups. Uniformly over admissible $q$,
$Z$ is bounded above and below, and every included cell probability
is bounded below. Thus $\mathcal W$ is bounded below on this box by
$\mathcal W=\frac12\sum_{i,l}p_i p_l\|z_i-z_l\|^2$ and comparison with the
normalized restriction just described. The conditional density of
$\xi$ is at least a constant times $\prod_j\mu_j(h)$ throughout
the box, by the same empty-word integral.

For fixed $\xi$ on the box, the function
$Q(q)=Z^{m+1}D(p)$ is a nonnegative polynomial in $q$ of degree
at most $m+1$. This follows by homogenizing $D$ with $\sum_i p_i=1$.
The integral of $|Q|$ on $q_i\ge1/(2N)$ is a norm on the finite
dimensional polynomial space restricted to the simplex. It controls
the supremum on the \emph{whole} simplex with a constant independent
of $\xi$. In particular we may evaluate $Q$ with the excluded
coordinates of $q$ set to zero. On this face $q_i\propto p_i e^{-\psi_i}$
reaches every $p\in\cF_{S'}$ and $Z$ is still bounded below, since
all included scores are bounded. Consequently the integral over
admissible $q$ controls $\sup_{\cF_{S'}}D$. Integration over the box
cancels precisely the factors $\mu_j(h)$ outside $S'$. This proves
\eqref{eq:face}.
\end{proof}

\section{A finite mixture that controls all the faces}\label{sec:mix}
We first keep the prior perturbation fixed. Then we combine
inequalities obtained at different perturbations. The combination
is chosen before seeing the procedure.

\subsection{Risk, short paths and a polynomial for the risk slack}
Put $U=T-\Tref_L$ and
\[
 D_i(p)=\min(i,B)-\E_p(L\wedge i),\qquad
 u_i=\frac{2}{(i-1+c)(i+c)(i+1+c)},\quad i\ge1 .
\]
Here $\E_p$ denotes sampling under $P_p$. The $D_i$ are nonnegative
by \eqref{eq:budget} and have degree at most $i-1$, since
$\{L\ge k\}$ uses only the first $k-1$ labels, their conditional
observations and the seed. Also $D_m(p)\ge\E_p(L-m)_+$.
For $f(n)=1/(n+c)$, telescoping its second differences gives
$f(n)=f(0)-\sum_{i\ge1}u_i\min(i,n)$. By nonnegative summation and
$\E(L_*\wedge i)=\min(i,B)$,
\begin{equation}\label{eq:curvature}
       \E_p f(L)-\E f(L_*)=\sum_{i\ge1}u_i D_i(p)\ge0 .
\end{equation}
The same argument gives a nonnegative difference for $f^2$ because
its second differences are positive and its first differences
tend to zero.

By Lemma~\ref{lem:post} the integrated risk is the sum of
$\E_h[\mathcal W/(L+c)]$ and $\E_h\|U-c\vartheta_h/(L+c)\|^2$.
The reference has $U=0$ and risk $\mathcal V_B$. Keeping just the posterior
variance for the competing design and using \eqref{eq:curvature}
shows that its worst risk is at least $\mathcal V_B-\|\vartheta_h\|^2$.
Letting $h$ go to zero proves minimaxity.

For any $(D,T)\in\cA_\eps$, set $s(p)=\mathcal V_B+\eps-R_{P_p}(D,T)\ge0$.
Retaining the square and using both convex sequences gives
\begin{align}
 \mathcal X(h)+\E_h s(p)&\le\eps+2c\,\E_h
              \frac{\ip{\vartheta_h}{U}}{L+c},\label{eq:X}\\
 \mathcal X(h)&=\E_h\|U\|^2+\sum_{i=1}^m u_i \E_h[\mathcal W D_i].\notag
\end{align}
This inequality uses the complete risk on all lengths.

Generate the first $m$ potential observations even if the procedure
stops earlier. Given them and the seed, the posterior mean $b$
satisfies $\|b\|\le(m+c/2)/(m+c)$ and
$\E_h[\mathcal W\mid Y_1,\ldots,Y_m,\text{seed}]
=(m+c)(1-\|b\|^2)/(m+c+1)$ by \eqref{eq:post}.
The event $L>m$ is measurable there. Hence
\begin{equation}\label{eq:long}
 \PP_h(L>m)\lesssim \E_h[\mathcal W\ind_{\{L>m\}}]\le\E_h[\mathcal W D_m]\lesssim \mathcal X(h).
\end{equation}
By Cauchy--Schwarz the long paths contribute at most
$C\|\vartheta_h\| \mathcal X(h)$ in absolute value to the last term of
\eqref{eq:X}. Shrink $h_0$ to absorb this term. No bound on the
output was used.

The risk slack $s$ need not be a polynomial. Introduce instead
\begin{align}
 D^\dagger(p)={}&\mathcal V_B+\eps-\|\theta(p)\|^2+\PP_p(L>m)\notag\\
 &-\E_p\big[\ind_{\{L\le m\}}\{\|T\|^2-2\ip{T}{\theta(p)}\}\big]\label{eq:proxy}\\
 ={}&s(p)+\E_p[\ind_{\{L>m\}}\|T-\theta(p)\|^2]
                       +\mathcal W(p)\PP_p(L>m).\notag
\end{align}
The first expression is a polynomial of degree at most $m+1$.
Its conditional moments are finite on each length-$m$ word by
taking the uniform cell law in the risk bound. The second expression
is nonnegative. Since $\|\Tref_L-\theta\|\le2$, \eqref{eq:long} gives
$\E_h D^\dagger\le\E_h s+C \mathcal X(h)$. This polynomial is the reason
that the third bound uses exactly one more observation.

\subsection{A simultaneous choice of perturbations}
For each length-$m$ word $y$, let $\mathcal Y_y$ be the conditional
expectation of $\ind_{\{L\le m\}}\|U\|^2$ given that potential word.
It depends only on the $Q_i$, the seed law and the procedure.
Write $Z(h)=\mathcal X(h)+\E_h D^\dagger$. By \eqref{eq:predict},
\eqref{eq:X} and Cauchy--Schwarz on each word,
\begin{align}
 \sum_y\mu(h)(S(y))\mathcal Y_y &\lesssim Z(h),\label{eq:pair1}\\
 Z(h)&\lesssim\eps+\left(\sum_j d_jh_j\right)
              \sum_y\mu(h)(S(y))\sqrt{\mathcal Y_y} .\label{eq:pair2}
\end{align}

\begin{lemma}[Mixture weights]\label{lem:mix}
There is a finite list of nonnegative perturbations $h$ with
$\sum_j h_j<h_0$ and weights $b_h>0$ of bounded total mass such
that for every group set $U'$,
\begin{align}
 M_{U'}:=\sum_h b_h\mu(h)(U')&\gtrsim\eps/A_{U'},\label{eq:mass}\\
 \sum_h b_h\left(\sum_jd_j h_j\right)\mu(h)(U')
                   &\lesssim\sqrt{\eps M_{U'}} .\label{eq:charge}
\end{align}
The notation $U'$ here denotes a set, independent of the error $U$.
\end{lemma}
\begin{proof}
For each set $S$, put $a=A_S$ and $t_j=\min(1,\sqrt a/d_j)$ for
$j\in S$, using $t_j=1$ if $d_j=0$. The $t_j$ in this paragraph
are computed at $S$. For $j\in T'\subseteq S$,
\begin{equation}\label{eq:remove}
 A_{T'\setminus\{j\}}\le A_{T'}\max\{t_j^2,\tau_j\}.
\end{equation}
Indeed this is monotonicity for $t_j=1$. Otherwise put
$x=A_{T'\setminus\{j\}}$. Since
$\min(d_j\sqrt x,x/\tau_j)\le A_{T'}$, either
$x\le A_{T'}^2/d_j^2\le A_{T'}t_j^2$ or $x\le A_{T'}\tau_j$.

Include $S$ in the list if $\tau_j<t_j^2$ for all $j\in S$.
This includes the empty set. For an included set, successive
removals with the same $t_j$ give
\begin{equation}\label{eq:chain}
        A_{T'}\le a\,t(S\setminus T')^2\quad(T'\subseteq S).
\end{equation}
Choose fixed $0<\delta<1$ with $J\delta<h_0$ and set
\[
 h_j=\delta t_j\quad(j\in S),\quad h_j=0\quad(j\notin S),
 \qquad b_h=\frac{\eps}{a\,t(S)} .
\]
By \eqref{eq:chain}, $b_h\le t(S)\le1$. This term alone contributes
at least $\delta^{|S|}\eps/A_S$ to $M_S$. For a set not included,
remove any $j$ with $\tau_j\ge t_j^2$. Then
$M_S\ge\tau_j M_{S\setminus\{j\}}$ and
$A_{S\setminus\{j\}}\le A_S\tau_j$ by \eqref{eq:remove}.
Induction proves \eqref{eq:mass}.

Fix one included $S$ and put $T'=U'\cap S$ and
$p_0=\tau(U'\setminus S)$. On $S$ we have $\mu_j(h)\le 2t_j$.
Also $\sum_jd_jh_j\le J\delta\sqrt a$. The corresponding summand
in \eqref{eq:charge} is therefore at most a constant times
\[
 \frac{\eps p_0}{\sqrt a\,t(S\setminus T')}
 \le\frac{\eps p_0}{\sqrt{A_{T'}}}
 \lesssim\sqrt{\eps M_{U'}} .
\]
The last inequality uses $M_{U'}\ge p_0 M_{T'}$, $0\le p_0\le1$
and \eqref{eq:mass}. There are at most $2^J$ summands.
\end{proof}

\subsection{Combining the inequalities}
A zero component of $h$ need not give a proper density. For each
listed vector use $h+\zeta\mathbf 1$ with $\zeta>0$ small and the
same weights. Write $\overline Z$ for the upper limit of the
weighted sum of $Z$ as $\zeta\downarrow0$. The right side of
\eqref{eq:pair2} is continuous in $h$ and all $\mathcal Y_y$ are finite.
By \eqref{eq:pair1}--\eqref{eq:charge},
\[
 \sum_y M_{S(y)}\mathcal Y_y\lesssim\overline Z
 \lesssim\eps+\sum_y\sqrt{\eps M_{S(y)}\mathcal Y_y}
 \lesssim\eps+\sqrt{\eps\overline Z}.
\]
Thus $\overline Z\lesssim\eps$. The number of words is at most $N^m$.
In particular $\mathcal Y_y\lesssim A_{S(y)}$. Applying Lemma~\ref{lem:face}
to each $D_i$ and to $D^\dagger$ (using $\mathcal W\le1$ for the latter),
then summing and taking the same limit, gives
\begin{equation}\label{eq:output}
 \mathcal Y_y\lesssim A_{S(y)},\quad
 \sup_{\cF_S}D_i\lesssim A_S\ (1\le i\le m),\quad
 \sup_{\cF_S}D^\dagger\lesssim A_S .
\end{equation}
Every constant here is uniform in the conditional observations.
No limiting prior is needed.

\section{From risk to the observed experiment}\label{sec:record}

\subsection{The role of degree}
A polynomial $D$ on the simplex of degree at most $k$ satisfies
\[
 \sup_p |D(p)|\lesssim_{N,k}\max_{|S|\le k}\sup_{\cF_S}|D|.
\]
Indeed, homogenize to degree $k$. Each monomial is supported on
at most $k$ cells and its coefficient can be read from the
restriction to those cells. A homogeneous polynomial vanishing
on the corresponding simplex vanishes on its positive cone.
Thus the right side is a norm and finite dimensionality gives
the bound. Apply this observation to \eqref{eq:output}. Set
\[
                 a_-=A^{[m-1]},\quad a_0=A^{[m]},\quad a_+=A^{[m+1]} .
\]
Every $P$ has the required cell decomposition, with arbitrary
admissible conditional laws on cells of probability zero. Hence
\begin{align}
 \sup_P D_i(P)&\lesssim a_-\quad(1\le i\le m),
 &\sup_P\PP_P(L>m)&\lesssim a_-,\label{eq:global}\\
 \sup_P D^\dagger(P)&\lesssim a_+,
 &\sup_P\E_P[\ind_{\{L\le m\}}\|U\|^2]&\lesssim a_0 .\label{eq:short}
\end{align}
The last bound follows by averaging the $\mathcal Y_y$.
The nonnegative terms in \eqref{eq:proxy} control $\mathcal V_B-R_P$ and
the long-path risk. On long paths
$\|U\|^2\le2\|T-\theta\|^2+8$, proving the upper bound in
\eqref{eq:resultU}. In the unit ball the simpler bound
$\|U\|^2\le4$ proves \eqref{eq:resultT}. Under the moment assumption
H\"older's inequality gives an additional bound
$2R^2\PP_P(L>m)^{1-2/q}+2\PP_P(L>m)$ on the long-path contribution,
with the first factor interpreted as $2R^2$ at $q=2$.
This proves the upper half of Theorem~\ref{thm:moment}.

\subsection{Uniform control of the stopping probabilities}
Average the indicator of stopping at length $l$ over the seed
with the first $l$ observations fixed. Symmetrize this function
over the $l!$ permutations and call the result $b_l$. The law of
the stopped observations after uniform random reordering has
density $b_l$ with respect to $P^{\otimes l}$ at length $l$.
Put $g_l=b_l-\omega_l$. With $D_{-1}=D_0=0$, subtraction of
successive survival probabilities gives
\begin{equation}\label{eq:diff}
        \int g_l\,dP^{\otimes l}=D_{l+1}(P)-2D_l(P)+D_{l-1}(P),
                       \quad 0\le l<m .
\end{equation}
For $1\le l<m$ and a word $y$ of $l$ cells, take arbitrary admissible laws
$R_1,\ldots,R_l$ concentrated on the respective cells. For every
nonempty subset $C$ of the positions let $P_C$ be their average
over $C$. By symmetry,
\[
 \int g_l\,d\bigotimes_{i=1}^l R_i
 =\frac1{l!}\sum_{C\ne\varnothing}(-1)^{l-|C|}|C|^l
                           \int g_l\,dP_C^{\otimes l}.
\]
Expansion cancels terms missing a position. By \eqref{eq:output}
and \eqref{eq:diff} the absolute value is at most $C_B' A_{S(y)}$
with the geometric constants understood. Use point masses in the
full model. In the dominated model condition $\mu$ on the cells
of increasing finite partitions refining the original cells and
generating the Borel field. The resulting rectangular averages
converge almost everywhere by conditional expectation convergence.
We obtain
\begin{equation}\label{eq:local}
             |g_l|\lesssim A_{S(y)}\le a_-,\qquad l<m,
\end{equation}
pointwise or $\mu^{\otimes l}$-almost everywhere as appropriate.
The empty word follows directly.

Let $h_m$ be the symmetrized seed probability of continuing beyond
$m$ on a potential $m$-tuple. Its integral is bounded by
\eqref{eq:global}. The same polarization at degree $m$ now gives
$h_m\lesssim a_-$ on the whole domain, up to common null sets.
On each potential $m$-tuple the probabilities of stopping by $m$
and of continuing sum to one. Averaging over permutations gives
\[
 g_m=-h_m-\sum_{l<m}\binom ml^{-1}
                 \sum_{|C|=l}g_l(x_C).
\]
Thus $|g_m|\lesssim a_-$ as well. Integrating the absolute errors
through $m$ and adding the tail proves $\lambda\lesssim a_-$.

\subsection{Order, the seed and exact extraction}
A multiset may be sorted measurably by a fixed Borel order. For
each permutation of this list compute the original probability
of stopping on that ordered prefix, averaged over the seed.
Choose a permutation in proportion to these probabilities,
counting repeated permutations with multiplicity. Then draw the
seed from its original law restricted to the event producing this
stop on the chosen order and normalized. Use arbitrary fixed
defaults for zero denominators. These kernels are measurable by
integration of the stopping indicators. Exchangeability shows
that they restore the record under every $P$. They also show
that omitting the seed loses no information. Applying the target
restoration to the source multiset bounds both deficiencies by
$\lambda$.

For some uniform $C$, put $s=(1-C a_-)_+$. Since the positive
$\omega_l$ are fixed by $B$, the bounds through $m$ imply
$b_l\ge s\omega_l$ for all supported lengths. After random reordering,
accept with probability $s\omega_l/b_l$ at these lengths, rejecting
zero denominators and clipping to one on exceptional sets.
The accepted measure is exactly $s\omega_l P^{\otimes l}$ at
length $l$. Write $\eta_*$ for the law of the reference seed
and $L_*(u)$ for the length chosen by seed $u$. On success supply
a seed independently of the reordered observations \emph{given the
accepted length}, drawing from
\[
 \eta_{*,l}(A)=
 \frac{\eta_*(A\cap\{u:L_*(u)=l\})}{\omega_l}
                  \qquad(\omega_l>0).
\]
The rule on a zero-weight branch is immaterial. For each supported
$l$ the resulting joint measure is
$s\,\eta_*|_{\{L_*=l\}}\otimes P^{\otimes l}$, with the length
tag understood. Thus the full successful record has law
$sQ_P^{D_*}$ as a subprobability measure. On failure return the sorted sample and its length.
The combined output always retains the
multiset, so the restoration just described reverses the rule.
In particular at $s=1$ the equivalence is exact. This argument
proves the upper bounds for all seven errors.

For example, let $B=3/2$, let $W_*$ be uniform on $[0,1]$, and use
$L_*(W_*)=1+\ind_{\{W_*<1/2\}}$. Even with $D=D_*$ and $s=1$,
redrawing $W_*$ from its unconditional law would yield an inconsistent
length and seed with probability $1/2$. The conditional draw above
assigns probability zero to that event.

\section{Procedures attaining the three orders}\label{sec:lower}
\subsection{A correction at each specified position}
Fix a cell word $y$ of length $k\le m+1$. Choose an order attaining
$A_{S(y)}$ in \eqref{eq:rec}, deleting updates which leave the value
unchanged. For the remaining groups $j_1,\ldots,j_s$ write
$x_0=\eps$, $x_l=F_{j_l}(x_{l-1})$, so $x_s=A_{S(y)}$. Each active
step has
\begin{equation}\label{eq:active}
 d_{j_l}>0,\qquad x_l^2/d_{j_l}^2\le x_{l-1},\qquad
                         \tau_{j_l}x_l\le x_{l-1}.
\end{equation}
Reorder the word so that its first $s$ cells represent these
groups in that order. Let $C_l$ be agreement with the first $l$
specified cells, $G_l=\PP_P(C_l)$ and $G_0=1$. For $l=m+1$ the
probability is defined using one extra potential observation.

On the branch scheduled for $m$ observations first consider the
estimate $\Tref_m+H_y$, with
\begin{equation}\label{eq:correction}
          H_y=\sum_{l=1}^s a_l\ind_{C_{l-1}}v_{j_l},\qquad
          a_l=\lambda_0\gamma^l x_l,\qquad 0<\lambda_0\le1 .
\end{equation}
Even the last correction for $s=m+1$ uses at most $m$
observations. Put $\kappa=2c\beta_* /(m+c)>0$.

\begin{lemma}[Risk available after correction]\label{lem:gain}
For a fixed sufficiently small $\gamma\in(0,1)$ the change in
risk on the scheduled branch, relative to $\Tref_m$, is at most
\begin{equation}\label{eq:gain}
             \lambda_0\eps/4-\kappa a_s G_s
\end{equation}
if $s>0$ and zero otherwise. Moreover
$\|H_y\|\le C\lambda_0\sqrt{x_s}$. Projection onto the convex hull
preserves the risk bound.
\end{lemma}
\begin{proof}
Let $p^\beta_j=\sum_{i:j(i)=j}\beta_i p_i$. The first $l-1$
specified cells are outside group $j_l$, so their inner products
with $v_{j_l}$ equal $-\tau_{j_l}$. The other observations are
independent of $C_{l-1}$. Thus the cross term with the reference
error from correction $l$ is
\[
 \frac{2a_l G_{l-1}}{m+c}
       \{c\tau_{j_l}-(l-1+c)p^\beta_{j_l}\}.
\]
This formula includes $l=m+1$ when there are no remaining
observations. Since $G_{l-1}p^\beta_{j_l}\ge\beta_*G_l$, the total
risk increment is bounded above by
\begin{equation}\label{eq:cost}
 \sum_{l=1}^s\left[
 \left((m+1)M^2 a_l^2/d_{j_l}^2+2a_l\tau_{j_l}\right)G_{l-1}
                              -\kappa a_lG_l\right].
\end{equation}
Here we bounded the squared norm of a sum by $s$ times the sum of
the squared norms. Choose $\gamma$ with
$(m+1)M^2\gamma^2+2\gamma\le\min(1/4,\kappa/2)$.
By \eqref{eq:active} the first positive term costs at most
$\lambda_0\eps/4$. Each later term costs at most
$\kappa a_{l-1}G_{l-1}/2$. This proves \eqref{eq:gain}.
Also $a_l/d_{j_l}\le\lambda_0\gamma^l\sqrt{x_{l-1}}$.
Sum these bounds and use nonexpansiveness of projection and
membership of the target in the hull.
\end{proof}

\subsection{The experiment uses $m-1$ positions}\label{sec:change}
Choose a word of length $r=m-1$ with $A_{S(y)}=a_-$, filling unused
positions with a base cell. Use \eqref{eq:correction} with
$\lambda_0=1$ on the scheduled $m$ branch. On $C_r$ only, with
probability $\xi=\gamma_* a_-$, replace $m$ by $r$ or $m+1$
with equal probabilities. Return zero on both replacements.
Use the reference rule on the other scheduled length. The decision
uses just $r$ observations and preserves the expected length for
every law.

Couple to the hypothetical corrected procedure that always takes
$m$ on the scheduled branch. A replacement adds at most $\xi G_r$
to its expected loss there, since the loss at zero is at most one.
For $s>0$ use $G_r\le G_s$ and choose
\[
          0<\gamma_*\le\min\{1/4,\kappa\gamma^{m+1}/2\}.
\]
For $s=0$ use $a_-=\eps$. The overall risk is at most
$\mathcal V_B+\eps/2$ after projection. The comparison was made before
conditioning on keeping the scheduled length. Such conditioning
could otherwise invalidate the independence in Lemma~\ref{lem:gain}.

To detect this change with binary decisions, split the cells into
two nonempty classes. Give the first class probabilities $3/4$ and
$1/4$ under the two hypotheses. Within each class use equal cell
probabilities and the same within-cell laws in both hypotheses.
The likelihood ratio on $C_r$ is constant, so prior odds can be
chosen to give posterior odds $1$ or $3$ there. The two choices
give the following optimal probabilities of a correct decision.
\begin{center}
\small
\begin{tabular}{@{}ccccc@{}}
\toprule
Posterior odds & No new draw & One & Two & One minus average of zero and two\\
\midrule
$1$ & $1/2$ & $3/4$ & $3/4$ & $1/8$\\
$3$ & $3/4$ & $3/4$ & $27/32$ & $-3/64$\\
\bottomrule
\end{tabular}
\end{center}
For equal odds a split pair is a tie. For odds $3$ the first draw
creates a tie with probability $3/8$, and the second draw then
improves the success probability by $1/4$. These facts give both
rows. The random branch choices are observed and have no likelihood
factor. All unaffected parts cancel. The gain of the better design
in either comparison is at least $3w\xi(4N)^{-r}/64$ since each
cell has probability at least $1/(4N)$ under both hypotheses.

An approximation of a binary rule with uniform error $a$ changes
its prior success probability by at most $a$. Hence each direction
of $\delta_2$ has a lower bound of order $a_-$. All the other
errors dominate one of these two errors. This proves
\eqref{eq:resultD} with a single design for all seven lower bounds.
For any specified word $y$ of length $r$, using its own $A_{S(y)}$
instead gives a lower bound $w\gamma_* A_{S(y)}/(2r!)$ on $g_r$
throughout its cell rectangle. Thus \eqref{eq:local} is sharp
there as well.

\subsection{The bounded estimate uses $m$ positions}\label{sec:estimate}
Keep $D_*$ and take a word of length $m$ attaining $a_0$.
On the scheduled $m$ branch use \eqref{eq:correction}, and on
$C_m$ also add
\[
       \sigma b\sqrt{\lambda_0 a_0}\, z_{y_1},
\]
where $\sigma$ is an independent fair sign and $y_1$ the first
specified cell. The extra risk is $b^2\lambda_0 a_0G_m$. Choose $b>0$ with
$0<b^2\le\min(1/4,\kappa\gamma^{m+1}/2)$. This cost is covered
by \eqref{eq:gain} when $s>0$ and by the original allowance when
$s=0$. Project onto the hull.

To see what survives projection, omit $H_y$ for a moment. On $C_m$
both signed estimates without $H_y$ belong to the hull if
$b\sqrt{\lambda_0}\le\min(1,c)/(m+c)$. Indeed $\Tref_m$ assigns
weight $1/(m+c)$ to its first observation and $c/(m+c)$ to zero,
and these two points can exchange the indicated weight.
Projection moves the corrected estimate relative to this feasible
point by at most $\|H_y\|\le C\lambda_0\sqrt{a_0}$.
Choose $\lambda_0>0$ small enough that the weight exchange is
feasible and $C\sqrt{\lambda_0}\le b/2$. Then the projection lies
within $b\sqrt{\lambda_0 a_0}/2$ of the corresponding feasible point,
and hence at least that far from $\Tref_m$ for each sign. Under the
uniform cell distribution $G_m=N^{-m}$, proving \eqref{eq:resultT}.

\begin{remark}[Using the observed order instead of a sign]
The lower bound in \eqref{eq:resultT} still holds when the estimate
depends only on the ordered cell labels and their number. Keep the
random choice of length. Choose the maximizing word $y$ with
$y_1\ne y_m$. If $s=m$, the active groups are distinct. If $s<m$,
fill the last position with a label different from the first.
This preserves the active prefix, which already attains $a_0$,
so no additional group can increase the value.
There are at least two labels by \eqref{eq:center}, and $m\ge2$.

Let $f_\sigma(x)$ denote the projected estimate above for the fixed
sign $\sigma\in\{-1,1\}$ and a word $x$ of either scheduled length.
Write $x^{\rm rev}$ for its reversal and put
\[
      g_\sigma(x)=\tfrac12\{f_\sigma(x)+f_{-\sigma}(x^{\rm rev})\}.
\]
Both rules take values in the hull. Conditional on either scheduled
length of positive probability, the word and its reversal have the
same law. By convexity each $g_\sigma$ has risk at most that of
the estimate using an independent fair sign.

Put $t=b\sqrt{\lambda_0 a_0}$. On $y$ each $f_\sigma(y)$ is within
$t/2$ of $\Tref_m(y)+\sigma t z_{y_1}$ by the projection bound.
Consequently $\|f_+(y)-f_-(y)\|\ge t$. The two values agree on
$y^{\rm rev}\ne y$, where the perturbation is absent. Thus
$\|g_+(y)-g_-(y)\|\ge t/2$. Fix in advance a sign giving distance
at least $t/4$ from $\Tref_m(y)$. At the uniform cell law the
contribution of $y$ alone is at least $wN^{-m}t^2/16$.
\end{remark}

\subsection{A gain at one distribution uses $m+1$ positions}
Choose a word of length $m+1$ attaining $a_+$ and keep the reference
design. If $s>0$, apply Lemma~\ref{lem:gain} with $\lambda_0=1$.
It gives a gain of order $a_+$ at the uniform law if $a_+$
is sufficiently large compared to $\eps$. A second procedure covers
the remaining case, including $s=0$.

To obtain a gain of order $\eps$ alone one can return one fixed vertex with probability
$\eps/4$ in place of the reference estimate. This changes the risk
by at most $\eps$ everywhere and improves it by $\eps \mathcal V_B/4$ at a law
concentrated on that vertex. For $s>0$ and
$a_+\ge \eps N^{m+1}/(\kappa\gamma^{m+1})$, the unmodified
correction alone gives a gain at least
$w\kappa\gamma^{m+1}a_+ N^{-(m+1)}/2$ by \eqref{eq:gain}.
For the complementary range use the vertex procedure alone.
This proves \eqref{eq:resultR}.

\subsection{An estimate with a moment bound}\label{sec:momentproof}
The unit-ball construction already supplies the $a_0$ term of
\eqref{eq:interp}. Choose words $z'$ and $y$ of lengths $r$ and
$m+1$ attaining $a_-$ and $a_+$, respectively. They need not agree
on the first $r$ positions. For $v=z',y$, let $G_v$ be the probability
of its entire word and put $a(v)=A_{S(v)}$. On the scheduled $m$
branch use the projected correction for $v$, retaining the reference
estimate on the scheduled $r$ branch. Choose a fixed $\lambda_0>0$
small enough that all outputs have norm at most $1-\delta_B$ for
some $\delta_B>0$. This is possible by Lemma~\ref{lem:gain},
$\|\Tref_l\|\le m/(m+c)$ for $l\le m$, and nonexpansiveness of
projection fixing zero. The risk of each rule is bounded by
\begin{equation}\label{eq:reserve}
              \mathcal V_B+\eps/2-w k_0 a(v)G_v,\qquad
 k_0=\min\{1/4,\kappa\lambda_0\gamma^{m+1}\}.
\end{equation}
For a nonempty active path this follows from \eqref{eq:gain}
and $G_v\le G_s$. With no active step, $a(v)=\eps$ and the
reference risk alone gives the bound.

Use the arithmetic mean of the two estimates. By convexity we may
subtract both terms $w k_0 a(v)G_v/2$ from $\mathcal V_B+\eps/2$ in bounding
its risk. On the scheduled $m$ branch, if the first $r$ cells form
$z'$, make a replacement with probability $\xi=k_0a_-/8$.
On replacement observe $n=r+m+1$ in total with probability $1/(m+1)$,
and $r$ otherwise. The conditional mean is $m$. Returning zero on
replacements costs at most $w\xi G_{z'}$, covered by the term for $z'$.

On the long replacement only, if the next $m+1$ cells form $y$,
replace zero by a vector of norm
\begin{equation}\label{eq:amp}
     A=b_1\min\{R a_-^{-1/q},\sqrt{a_+/a_-}\},
       \qquad 0<b_1\le1,\quad 1/\infty=0 .
\end{equation}
Choose one of $\pm A z_{y_1}$ in advance so that its inner product
with $\Tref_n$ on the concatenated word is nonpositive. This event
has probability $w\xi G_{z'}G_y/(m+1)$. Since
$\xi A^2\le k_0 a_+/8$ and $\xi\le k_0a_+/8$, its added risk is at most
\[
  (2A^2+2)w\xi G_{z'}G_y/(m+1)\le w k_0 a_+G_y/2 .
\]
The term for $y$ covers this cost. For finite $q$, the contribution
to the $q$th moment is at most $b_1^q R^q$. Choose $b_1$ with
$(1-\delta_B)^q+b_1^q\le1$. This works even at $R=1$, and for
$q=\infty$ we have $A\le R$ directly. At the uniform cell law
$G_{z'}G_y=N^{-n}$, and on the event the squared deviation is at
least $A^2$. This proves the second term in \eqref{eq:interp}.
A maximum of two lower bounds is at least half their sum.
Taking $q=2$ also proves \eqref{eq:resultU}, completing both theorems.

One variant uses two equally likely procedures, recording the choice.
The first keeps the correction for $y$ without replacement.
The second uses the correction for $z'$ with the replacement above.
An independent fair sign for the long output gives additional risk
equal to the event probability times $A^2$ in the second procedure.
The same bounds apply, with a factor $1/2$ in the deviation lower bound.

\begin{remark}[How long must the exceptional branch be?]
For the unrestricted lower bound we can require
$m-1\le L\le m+1$ on every path and $\E_P L=B$ for every $P$,
using only a finite seed. Keep just the corrected rule for $y$ in
\eqref{eq:reserve}. Independently replace a scheduled $m$ with
probability $\xi=\eps/4$ by $m-1$ or $m+1$ with equal shares.
This preserves the mean. The cost of returning zero on replacements
is at most $w\xi$. On the long replacement matching $y$ use
$\pm A z_{y_1}$ with $A^2=k_0a_+/\xi$, fixing the sign as above
using $\Tref_{m+1}(y)$. This costs at most
\[
    (2A^2+2)w\xi G_y/2 \le w k_0a_+G_y+w\xi .
\]
Combining with \eqref{eq:reserve} gives risk at most
$\mathcal V_B+\eps/2+2w\xi\le \mathcal V_B+\eps$. At the uniform cell law the squared
deviation is at least $w k_0 a_+N^{-(m+1)}/2$ in expectation.
\end{remark}

\section{Proof of the face classification}\label{sec:rankproof}
A word under a perturbed prior need not have probability of order
$h$ raised to its rank. We first give a way of using all the powers
that actually occur.

\begin{lemma}[Successive powers]\label{lem:levels}
Let $\mathcal Y_j\ge0$, $0\le j\le b$, be independent of $h$. Suppose
for $0<h<h_0$,
\[
 \sum_{j=0}^b h^j\mathcal Y_j\lesssim Z(h)\lesssim
 \eps+h\zeta+h\sum_{j=0}^b h^j\sqrt{\mathcal Y_j},\qquad \zeta\ge0.
\]
Put $t=\eps+\zeta^2$, $h_i=t^{1/2^{i+1}}$. For sufficiently
small $t>0$ and each $0\le i\le b$,
\[
            Z(h_i)\lesssim h_i^{i+2},\qquad \mathcal Y_i\lesssim h_i^2 .
\]
It suffices that the two assumed inequalities hold at the displayed
levels $h_i$.
\end{lemma}
\begin{proof}
The terms with $j\ge i$ cost at most $C h^{1+i/2}\sqrt{Z(h)}$
and hence, after absorption, $C'h^{i+2}$. At $h=h_i$, both
$\eps$ and $h\zeta$ are at most $h_i^{i+2}$ since $2^i\ge i+1$.
For $j<i$, induction gives
$h_i^{j+1}\sqrt{\mathcal Y_j}\lesssim h_i^{j+1+2^{i-j}}\le h_i^{i+2}$.
The lower bound on $Z$ then gives the estimate for $\mathcal Y_i$.
\end{proof}

\subsection{Perturbing in the actual span}
Fix a set of test cells, add all of $A$, and for this subsection
relabel the resulting cells $1,\ldots,n$. Work in their span $G$,
write $b=\dim G-\dim H_0$, and put
\[
 a=n^{-1}\sum_i z_i,\quad M(\xi)=\max_i\ip{z_i}{\xi},\quad
 K=\{\xi\in G:M(\xi)=0\}.
\]
Since $M\ge0$, $K$ is the polar of the cone of the $z_i$.
The lineality space of that cone is $H_0$. Indeed the positive
representation on $A$ gives $\operatorname{cone}\{z_i:i\in A\}=H_0$.
Conversely, adding two representations of opposite vectors shows that
every generator involved belongs to $A$. Thus $\dim\operatorname{span}K=b$
by separation of closed convex cones. Finitely generated cones here
are closed since dependent generators in any nonnegative combination
can be eliminated one at a time, giving a finite union of closed
simplicial cones. The affine span is $G$, so compactness gives
$M(\xi)-\ip{a}{\xi}\ge\kappa_0\|\xi\|$ with $\kappa_0>0$.

Draw $q$ uniformly on $q_i\ge1/(2n)$ in the simplex. For $0<h<1/2$
use the conditional density on $G$
\[
 \pi_h(\xi\mid q)\ \propto\
 e^{ch\ip{a}{\xi}} Z_q^{-c},\qquad
 Z_q=\sum_i q_i e^{\ip{z_i}{\xi}},\qquad
 p_i=q_i e^{\ip{z_i}{\xi}}/Z_q.
\]
Its exponential tail follows from $Z_q\asymp e^M$ and
$M-h\ip{a}{\xi}\ge h\kappa_0\|\xi\|$.
The integration by parts of Lemma~\ref{lem:post} applies with
$\vartheta_h=ha$, since the score vectors now are the $z_i$ themselves.

For a word $y$ of length $l\le m+1$ with vector sum $s_y$ define
\[
 F_y=(l+c)M-\ip{s_y}{\xi},\qquad
 J_y=\operatorname{span}\{\xi:F_y(\xi)=0\},\qquad
 j_y=b-\dim J_y.
\]
As $F_y=cM+\sum_{i\in y}(M-\ip{z_i}{\xi})$, the zero cone is
$K$ intersected with the orthogonal complements of the observed
vectors. In particular $0\le j_y\le b$, with $j_\varnothing=0$.
We claim
\begin{equation}\label{eq:conepower}
 \int_G e^{-F_y(\xi)+ch\ip a\xi}\,d\xi\asymp h^{-\dim J_y},
 \qquad \PP_h(y\mid q)\asymp h^{j_y}.
\end{equation}
For the upper bound the polar of the zero cone is generated by
$(l+c)z_i-s_y$. A basis of $J_y^\perp$ and its negatives are in
this cone. Their nonnegative representations give
$F_y(\xi)\gtrsim\|\operatorname{proj}_{J_y^\perp}\xi\|$.
Also $F_y-ch\ip a\xi\ge F_y/2+hc\kappa_0\|\xi\|$.
Integrate in the two orthogonal spaces. For the reverse inequality
take $\xi=u+v$ where $F_y(u)=0$, $\|u\|\le1/h$ and
$v\in J_y^\perp$, $\|v\|\le1$. Then $F_y(u+v)\le F_y(v)$ and
$h\|\xi\|$ is bounded. The zero cone has positive relative volume
in its span inside the unit ball, with volume one in dimension zero.
This proves the integral estimate. The likelihood multiplies the
density by $\prod_{i\in y}q_i$ and changes its exponential factor
to the one in the integral, up to constants. Divide by the
empty-word integral to get the probability.

On a fixed small relative ball about uniform probabilities, the
prior on $p$ dominates a constant times $h^b$ times relative
Lebesgue measure. Restrict $\xi$ to a small ball about zero.
The empty-word bound gives conditional density at least a constant
times $h^b$ there. For each such $\xi$ the inverse map
$q_i\propto p_i e^{-\ip{z_i}{\xi}}$ stays in the allowed region
and has Jacobian bounded below on a common ball. Also $\mathcal W$ is
bounded below there, since the anchor cells contain distinct values.

Apply \eqref{eq:X}--\eqref{eq:proxy} with $Z(h)=\mathcal X(h)+\E_hD^\dagger$.
Set $\mathcal Y_j=\sum_{y:j_y=j}\mathcal Y_y$ over the length-$m$ words, using
the conditional short-path errors of \eqref{eq:pair1}.
Equation~\eqref{eq:conepower} and Cauchy--Schwarz give the two
hypotheses of Lemma~\ref{lem:levels} with $\zeta=0$.
Absolute integration on the small ball is a norm on polynomials
of degree at most $m+1$ on this simplex. Nonnegativity and the
density bound therefore give, at $h=h_b$,
\begin{equation}\label{eq:localrank}
 \max_{1\le i\le m}\sup_p D_i(p)+\sup_p D^\dagger(p)+
 \sup_p\E_p[\ind_{\{L\le m\}}\|U\|^2]
 \lesssim h_b^{-b} Z(h_b)\lesssim \eps^{1/2^b}.
\end{equation}
The last expectation is also a polynomial, of degree at most $m$.
The bound for larger $\eps\le1/4$ follows by increasing constants,
using $\sup_P\E_P\|T\|^2\le 2(\mathcal V_B+\eps)+2$.
All constants are uniform in the conditional cell laws.

Use the polynomial argument of Section~\ref{sec:record} on each
quantity separately. For a polynomial of degree $j$ we only
need at most $j$ test cells, hence $b\le\min(d,j)$. In particular
the local bound on $|g_l|$ for $l<m$ becomes $C\eps^{1/2^{d(y)}}$
on the word $y$. The global bounds \eqref{eq:global}--\eqref{eq:short}
hold with $a_-,a_0,a_+$ replaced by $t_{m-1},t_m,t_{m+1}$.
This proves all upper bounds by the same polarization, thinning
and moment arguments.

\subsection{A determinant correction for dependent directions}
The lower bounds need a direction that is favorable on average.
For this part return to the full configuration. Set $u_i=\Pi z_i$.
When $d=0$, all words have rank zero, no correction is needed
and the bounded construction supplies the moment lower bound.
For the following construction suppose $d>0$. The nonzero $u_i$
have a convex hull excluding zero.
Otherwise the corresponding average of the original vectors is
in $H_0$. Its negative can be represented by a nonnegative
combination of the anchors in $A$, contradicting the definition
of $A$. Choose a unit vector $e\in H_0^\perp$ such that
$b(u)=\ip{e}{u}>0$ on these projections. Write $v(u)=u/b(u)$.

For the first $j$ projected observations $u_1',\ldots,u_j'$ write
$I_j$ for linear independence and $G_j=\PP_P(I_j)$, with
$G_0=1$. On $I_j$ let $V_j$ be the matrix with columns $v(u_i')$,
and $P_j$ the orthogonal projection onto their span. Define
\[
 C_j=\left(\prod_{i=1}^j b(u_i')\right)
         \det(V_j^{\mathsf T}V_j)\,(1-P_j)e .
\]
Set $C_0=e$, and $C_j=0$ off $I_j$. The $C_j$ are bounded,
orthogonal to the first $j$ observed vectors and
satisfy $\E_P\|C_j\|^2\le C G_j$. We claim that
\begin{equation}\label{eq:detgain}
             \E_P\ip{C_j}{\theta(P)}\ge c_* G_{j+1}
                   \qquad(0\le j<d)
\end{equation}
for a fixed $c_*>0$.

Use a fresh observation in place of $\theta(P)$ and average over
which of the $j+1$ observations is last. A tuple containing a zero
projection contributes zero in every ordering. Otherwise let $v_i$
be the normalized columns, $M$ their Gram matrix and $P_{-i}$ the
projection onto the span of all columns except $i$. Let $D_i(x)$
denote the determinant obtained by replacing row $i$ of $M$ by
$(\ip{x}{v_l})_l$. This linear functional vanishes on the other
columns and equals $\det M$ at $v_i$. Subtracting $P_{-i}e$ from
$e$ leaves $D_i(e)$ unchanged. Expansion along row $i$ now gives
\[
 D_i(e)=\det M_{-i,-i}\,\ip{(1-P_{-i})e}{v_i}.
\]
Thus the term with $i$ last is $\big(\prod_l b(u_l')\big)D_i(e)$.
For dependent columns it vanishes, since either the other columns
are dependent or $v_i$ belongs to their span.

For independent columns, $\sum_i D_i(x)=\det M\,\ip{e}{x}$ on
their span, as can be checked on each $v_i$ using $\ip{e}{v_i}=1$.
Every $D_i(e)$ equals $D_i(P_{j+1}e)$. The average is therefore
\begin{equation}\label{eq:detavg}
 \frac{\prod_{l=1}^{j+1} b(u_l')}{j+1}
     \det M\,\|P_{j+1}e\|^2>0 .
\end{equation}
Here $P_{j+1}e\ne0$ since $\ip{e}{v_i}=1$ for each column $v_i$.
The determinant weights are essential to this calculation. For
example, take $e=(1,0)$ and normalized columns $(1,1),(1,2)$
in the projected plane. The two residual inner products without
the common positive factors are $-1/2$ and $2/5$. Their unweighted
mean is negative. Multiplication by the respective preceding
Gram determinants $2$ and $5$ gives mean $1/2$, as in
\eqref{eq:detavg} after division by the common product of the $b$'s.
There are only finitely many such tuples. Taking the minimum
and using exchangeability proves \eqref{eq:detgain}.

Fix any word $y$ of length at most $n+1$ and rank $s>0$.
On a branch scheduled for $n$ observations, use
\[
 H_y=\sum_{j=0}^{s-1}\lambda_0\gamma^{j+1}
                       \eps^{1/2^{j+1}}C_j,\qquad 0<\lambda_0\le1 .
\]
Write $a_j'$ for the coefficient of $C_j$. By orthogonality
and independence of the remaining draws,
\[
 \E_P\ip{C_j}{\Tref_n-\theta(P)}
       =-\frac{j+c}{n+c}\E_P\ip{C_j}{\theta(P)} .
\]
The increase in risk before projection is at most
$C\sum_j(a_j')^2G_j-c'\sum_j a_j'G_{j+1}$ with $c'>0$.
For small fixed $\gamma$, $C(a_0')^2\le\lambda_0\eps/4$
and $C(a_j')^2\le c'a_{j-1}'/2$ for $j>0$. Thus the increase is at most
\begin{equation}\label{eq:rankreserve}
    \lambda_0\eps/4-c''\lambda_0\eps^{1/2^s}G_s ,
       \qquad \|H_y\|\le C'\lambda_0\sqrt{\eps^{1/2^s}} .
\end{equation}
The probability of matching $y$ is at most $G_s$, by selecting
$s$ independent positions and using identical sampling. The
correction uses at most $s-1$ draws, including when $s=n+1$.

For each $l=r,m,m+1$ take a word of length $l$ containing
$\min(l,d)$ independent projections, filling with anchors when
needed. Use $n=m$ and \eqref{eq:rankreserve} on the scheduled
branch. For rank zero use no correction and the original allowance.
The construction of Section~\ref{sec:change} now uses replacement
probability a small constant times $t_r$ on the specified $r$-word.
The signed perturbation of Section~\ref{sec:estimate} has size
$b\sqrt{\lambda_0 t_m}$, and the same bound on $\|H_y\|$ makes
projection harmless for the lower bound. For the gain the uniform
law gives $G_s\ge N^{-(m+1)}$ and the fixed-vertex alternative
still works when $t_{m+1}=O(\eps)$. Finally \eqref{eq:rankreserve}
gives \eqref{eq:reserve} for the two words of lengths $r$ and
$m+1$, with $t_r$ and $t_{m+1}$ respectively and a common smaller
positive constant. The two-procedure variant in
Section~\ref{sec:momentproof} with amplitude
$b_1\min\{R t_r^{-1/q},\sqrt{t_{m+1}/t_r}\}$ therefore applies
unchanged, including its moment check. This proves
Theorem~\ref{thm:rank}.

\section{What changes at an integer budget?}\label{sec:boundary}

At fixed budget the seven comparisons have the same order. A small
change in the probability of a rare length can have a much larger
effect on exact extraction than on testing. Whether we must be able
to reverse the extraction matters only at one end of a budget interval.

Throughout this section fix an integer $k\ge1$ and write
\[
 B=k+w,\qquad 0\le w\le1,\qquad u=1-w,\qquad m=k+1,\qquad
 a_i=A^{[i]} .
\]
We use these indices even at $w=0$, and allow $B=1$ here.
At that endpoint $m$ denotes the unused longer length, not
$\lceil B\rceil$. The law of $L_*$ is still the point mass at $B$.
The reference probabilities are $u,w$ at $k,m$. In particular
$\sqrt k\le c\le\sqrt m$ by \eqref{eq:c}. All constants in this
section may depend on $k$ and the geometric constants of
Theorem~\ref{thm:main}, uniformly in $w$.

\begin{theorem}[Comparison at a moving budget]\label{thm:boundaryD}
Under the hypotheses of Theorem~\ref{thm:main}, let $0<\eps\le1/4$.
Take each supremum over $\cA_\eps^{\rm hull}$ or $\cA_\eps$.
For $\Delta$ equal to $\lambda$ or either direction of $\delta$
or $\delta_2$,
\begin{align}
 \sup\Delta(D,D_*)&\asymp a_{k-1}+\min\{w,a_k\}=:{\mathfrak D}_w,\label{eq:bdD}\\
 \sup t_{\rm ext}(D)&\asymp
 \begin{cases}
   \min\{1,a_k/w\},&w>0,\\
   a_{k-1},&w=0,
 \end{cases}\label{eq:bdE}\\
 \sup t_{\rm rev}(D)&\asymp
 \min\{1,\ind_{\{w>0\}}a_k/w+\ind_{\{u>0\}}a_{k-1}/u\}.
 \label{eq:bdRev}
\end{align}
A term with zero denominator in \eqref{eq:bdRev} is omitted.
The upper bounds do not require \eqref{eq:dual}.
\end{theorem}

For example, take five grades with cumulative loss and $k=1$.
At $w=\sqrt\eps$, both testing errors are of order $\sqrt\eps$
while both extraction errors are bounded away from zero. At
$u=\eps$, ordinary extraction has error of order $\sqrt\eps$
while reversible extraction still has error bounded away from zero.
At $u=0$ the latter error falls to order $\sqrt\eps$.

\subsection{Uniform estimates for the two lengths}
The arguments through \eqref{eq:local} apply with these indices.
Indeed $\E(L_*\wedge i)=\min(i,B)$ at both endpoints, and
\eqref{eq:c} continues to give constant risk. All prior integral
bounds use $c$ in the compact interval $[\sqrt k,\sqrt m]$.
The curvature weights through $m$ stay bounded below, as does the
conditional lower bound on $\mathcal W$ used in \eqref{eq:long}. No division
by a reference probability is needed through the bound
$|b_m-w|\lesssim a_k$. This also gives the minimax assertion at $B=1$.

By the degree of $D_k$ and \eqref{eq:output},
\begin{equation}\label{eq:bdshort}
 \E_P(k-L)_+=D_k(P)\lesssim a_{k-1},\qquad
 \E_P(L-k)_+\le w+D_k(P).
\end{equation}
Since $b_k\le1$, the multiset distance to the fixed length $k$
experiment is at most $\sup_P\PP_P(L\ne k)$. The reference has
distance $w$ to that experiment. The triangle inequality and the
existing bound $\lambda\lesssim a_k$ give \eqref{eq:bdD} from above.

We need a one-sided refinement of \eqref{eq:local},
\begin{equation}\label{eq:bdone}
                b_k\ge u-Ca_{k-1},\qquad b_m\ge w-Ca_k .
\end{equation}
Only the first assertion needs proof. By \eqref{eq:bdshort},
$\int(b_k-u)\,dP^{\otimes k}\ge-2D_k(P)$.
On tuples meeting fewer than $k$ positive groups the desired
bound already follows from \eqref{eq:local}. For a word meeting
$k$ positive groups, choose one conditional law on each specified
cell and take $P$ to be their equal mixture. In the expansion of
the integral all terms with a repeated cell are $O(a_{k-1})$ by
\eqref{eq:local}. The remaining terms are equal by symmetry and
have total mixing weight $k!/k^k$. This proves the lower bound on
each such product average. Point masses or the refining partitions
used for \eqref{eq:local} give \eqref{eq:bdone} with the same null
set convention. For $k=1$ there are no repeated terms.

Thin each supported length as in Section~\ref{sec:record} using
\eqref{eq:bdone}. The relative shortfalls give the upper bound in
\eqref{eq:bdRev}, as well as \eqref{eq:bdE} at $w=0$.
For ordinary extraction at $w>0$, first thin to constant masses
$U=(u-Ca_{k-1})_+$ and $\mathcal W'=(w-Ca_k)_+$ of the two independent
product laws. Put $s=(1-2Ca_k/w)_+$. Then $sw\le \mathcal W'$ and
$s\le U+\mathcal W'$. Keep mass $sw$ at $m$, use $\min\{U,su\}$ at $k$,
and make up the rest of $su$ by deleting the last observation from
the unused mass at $m$. All these choices can be made independently
of the observations after thinning. Draw the reference seed
conditional on the \emph{output} length as in Section~\ref{sec:record}.
This proves the upper bound in \eqref{eq:bdE}.

\subsection{Length restrictions on exact extraction}
Fix the cell laws $Q_i$ as in Section~\ref{sec:prior} and let $p$
be interior. For any successful extraction of mass $s$,
\begin{equation}\label{eq:bdnecessary}
 sw\le\PP_p(L\ge m),\qquad
 s\omega_l\le\PP_p(L=l)\quad\text{if the extraction is reversible}.
\end{equation}
The case $s=0$ is immediate. For $s>0$, fix a cell count vector
$a$ of a successful output.
Its probability is a constant times $p^a=\prod_i p_i^{a_i}$.
Decomposition by the input counts $n$ gives a sum of nonnegative
terms $c_n p^n$ with coefficients independent of $p$. Since $N\ge2$, letting a
single coordinate $p_i$ tend to zero with all the others bounded
away from zero shows that $c_n>0$ requires $n_i\ge a_i$.
This proves the first inequality.

For the second, compare $p$ with any other interior $p'$.
Under $p$, the likelihood ratio of the flagged output is the
conditional expectation of the input likelihood ratio given that
output. Apply conditional Jensen to $f(t)=1/(1+t)$, bounded and strictly
convex for $t\ge0$. A reverse kernel gives the opposite
inequality between the two expectations of $f$. Strict convexity
therefore makes the two likelihood ratios equal almost surely in
the forward coupling. On success these ratios are $(p'/p)^a$
and $(p'/p)^n$, respectively, with componentwise division.
Taking a countable dense family of $p'$ and using continuity gives
equality throughout the interior on one event of full probability.
Varying one coordinate toward zero again yields $n=a$. This proves
\eqref{eq:bdnecessary}, even if the failure output retains all
the original information.

\subsection{Two perturbations of the scheduled length}\label{sec:bdpert}
For each $l\in\{k,m\}$ of positive reference mass choose a word
$y$ of length $l-1$ attaining $a_{l-1}$, filled with base cells
if necessary. On the branch of larger reference probability
(at least $1/2$) apply Lemma~\ref{lem:gain} at its scheduled length
to this word and project. The lemma applies at either length $n$,
with any word of length at most $n+1$. Its proof uses the same contrasts and
\eqref{eq:active}, and its constants can be chosen for both lengths
and the whole interval of $c$. Use the order specified by the
lemma. Writing $G_y$ for the word probability, the risk of the
resulting procedure is bounded by
\begin{equation}\label{eq:bdreserve}
                  \mathcal V_B+\eps/2-c_0 a_{l-1}G_y
\end{equation}
with fixed $c_0>0$. Indeed the active prefix has probability at
least $G_y$. If no update is active, $a_{l-1}=\eps$ and the
allowance alone gives the displayed inequality with $c_0\le1/4$.
This argument gives the same reserve for \emph{any} word of length
at most $m$, with its own $A_{S(y)}$.

On the branch scheduled for $l$, on observing $y$, replace $l$
by $l-1$ or $l+1$ with equal shares and total conditional probability
$\xi_l/\omega_l$, where
\[
                \xi_l=b\min\{\omega_l,a_{l-1}\},\qquad 0<b\le c_0 .
\]
Return zero on a replacement. The expected length is unchanged.
Relative to the unconditionally scheduled corrected rule the extra
risk is at most $\xi_lG_y$, also when both operations use the same
branch. For $l=1$ the word is empty and the two lengths are $0,2$.

The two tests of Section~\ref{sec:change}, with prefix length
$l-1$, give lower bounds $3\xi_l(4N)^{-(l-1)}/64$ in both directions.
For $w\le1/2$, $\xi_k\gtrsim a_{k-1}$ and $\xi_m$ supplies the second
term of \eqref{eq:bdD} when $w>0$. For $w\ge1/2$ the $m$ perturbation
alone suffices. At the uniform cell law the $m$ perturbation removes
$\xi_m N^{-k}/2$ from $\PP_p(L\ge m)$, while the $k$ perturbation
removes $\xi_k N^{-(k-1)}$ from $\PP_p(L=k)$. Apply
\eqref{eq:bdnecessary} to the two procedures separately, omitting
absent branches. For $w=0$ use $\delta(D,D_*)\le t_{\rm ext}(D)$.
This completes the proof of Theorem~\ref{thm:boundaryD}.

\subsection*{Two binary examples at the endpoints}
Take all laws on $\{-1,1\}$, with $z(x)=x$. Write $\mathcal V_b$ for
the value at budget $b$ and $\mathcal V_1=1/4$. The following are values
for particular procedures, distinct from worst-case bounds.

For $B=1+w$, $0<w<1$, take exactly one draw and return $Z_1/2$.
The risk is $1/4$. The length-one part of the reference procedure
alone implies $\mathcal V_B\ge(1-w)/4$, so $\eps=w/4$ suffices.
The multiset distance is $w$ and truncation gives
$\delta(D_*,D)=0$. With prior odds $3:1$ on the two success
probabilities $3/4,1/4$, one and two observations give optimal
correct decision probabilities $3/4$ and $27/32$, respectively,
by summing the larger weighted likelihood for each word. Thus
\[
 3w/32\le\delta_2(D,D_*)\le\delta(D,D_*)\le w.
\]
Yet $t_{\rm ext}=t_{\rm rev}=1$ by \eqref{eq:bdnecessary} because the input
never has two observations.

For $B=2-u$, $0<u<1$, take zero observations with probability
$u/2$ and two otherwise, independently of the data. Estimate by
zero or $Z_2/(2+\sqrt2)$, respectively. The expected length is $B$
and the risk is at most $(1-u/2)\mathcal V_2+u/2\le \mathcal V_B+u/2$ by
monotonicity of the minimax value. Here
\[
 \lambda=u,\qquad t_{\rm ext}=u/2,\qquad t_{\rm rev}=1 .
\]
An empty input cannot succeed, by the count argument above.
Every length-two input can succeed by choosing the output length
with the reference probabilities, truncating if necessary and
restoring its conditional seed. Reversibility is impossible at
positive success mass because length one is absent from the input.

\subsection{The estimator near an integer}\label{sec:bdT}
One more transition occurs in the risk. For a word using $m+1$
distinct positive groups, the correction for its last group needs
the branch of mass $w$. Its squared cost is paid on that branch
alone. Its bias cost, in contrast, is linear in its amplitude.
Define
\begin{align}
 {\mathfrak T}_w&=a_k+\min\{w,a_m\},\notag\\
 {\mathfrak H}_w&=a_m+\max_{\substack{|S|=m+1\\ j\in S}}
       \min\left\{d_j\sqrt{w A_{S\setminus\{j\}}},
                       A_{S\setminus\{j\}}/\tau_j\right\},
 \label{eq:bdH}
\end{align}
with an empty maximum equal to zero. At $w=0$ these quantities
reduce to $a_k$ and $a_m$. At $w\ge1/2$ they are comparable to
$a_m$ and $a_{m+1}$ by \eqref{eq:rec}.

\begin{theorem}[Estimation at a moving budget]\label{thm:boundaryT}
With the same conventions as Theorem~\ref{thm:boundaryD}, the
suprema in \eqref{eq:resultT}, \eqref{eq:resultR} and
\eqref{eq:resultU} are of orders ${\mathfrak T}_w,{\mathfrak H}_w,{\mathfrak H}_w$, respectively.
The same choices of output class as in Theorem~\ref{thm:main}
apply. Under the moment restriction of Theorem~\ref{thm:moment},
put $\zeta=1-2/q$. The squared deviation has order
\begin{equation}\label{eq:bdmoment}
 a_k+\min\{a_m,R^2w^\zeta\}+\min\{{\mathfrak H}_w,R^2{\mathfrak D}_w^\zeta\}.
\end{equation}
At $w=0$ omit the middle term. Only the upper bounds are asserted
without \eqref{eq:dual}.
\end{theorem}

\begin{proof}
For $L\le k$, append a base cell to each potential $k$-word in
\eqref{eq:output}. The conditional expectation of
$\ind_{\{L\le k\}}\|U\|^2$ is unaffected by this extra cell, hence
its unconditional expectation is $O(a_k)$. For $L=m$ the corresponding
bound is $O(a_m)$. By \eqref{eq:bdshort} and \eqref{eq:global},
\[
 \PP_P(L\ge m)\lesssim w+a_{k-1},\qquad
 \PP_P(L>m)\lesssim {\mathfrak D}_w .
\]
This proves the unit-ball upper bound.

We claim $\sup_p D^\dagger(p)\lesssim {\mathfrak H}_w$. Set $n=m+1$ and let
$\mathcal B$ be the symmetric $n$-linear form associated with
$D^\dagger$ homogenized to degree $n$ using $\sum_i p_i$. Write
$e_i$ for a coordinate vector on the cells. By \eqref{eq:output}
and polarization, $|\mathcal B(e_{i_1},\ldots,e_{i_n})|
\lesssim A_S$ where $S$ is the set of positive groups visited.
This is $O(a_m)$ unless $|S|=n$. In that case replace each argument
$e_i$ by
\[
                  r_i=e_i-\sum_{l\in I}\alpha_{il}e_l.
\]
The resulting change is $O(a_m)$ by multilinearity, since every
term with a base argument meets at most $m$ positive groups.
Each $r_i$ has total mass zero, bounded $\ell^1$ norm, and
$\|\theta(r_i)\|\le H d_{j(i)}$ by \eqref{eq:geom}.

In \eqref{eq:proxy} all terms of degree less than $n$ vanish on
these arguments because their homogenizations contain a factor
$\sum_i p_i$. Only
$2\ip{\theta(p)}{\E_p[\ind_{\{L=m\}}T]}$ remains.
The part with $\Tref_m$ is $O(a_k)$ on the signed arguments.
Indeed the symmetrized stopping density is $w+O(a_k)$ by
Section~\ref{sec:record}, and its constant part gives a multiple of
$\|\theta(p)\|^2(\sum_i p_i)^{m-1}$, which vanishes since $m\ge2$.
For the part with $U$, put a group $j$ in the $\theta$ position.
Expanding the other $m$ arguments gives words $y$ using only
positive groups in $S\setminus\{j\}$. Conditional on each such
potential word,
\[
 \big\|\E[\ind_{\{L=m\}}U\mid y]\big\|
 \le\sqrt{\PP(L=m\mid y)\mathcal Y_y}
 \lesssim \sqrt{(w+a_k)A_{S\setminus\{j\}}}.
\]
Here an ordered stopping probability is at most $m!$ times its
symmetrization, and the same bound holds after averaging over the
conditional observations. Averaging over the possible positions of
$\theta$ and using $\sqrt{a_k a_m}\le a_m$ yields
\[
 |\mathcal B(e_{i_1},\ldots,e_{i_n})|
 \lesssim \min\big\{A_S,\,
 a_m+\max_{j\in S}d_j\sqrt{w A_{S\setminus\{j\}}}\big\}.
\]
For every $j\in S$ one has $\tau_j A_S\le A_{S\setminus\{j\}}$.
To see this take a maximizing order of the recursion, use
$\tau_j F_j(x)\le x$ at step $j$ and
$tF_l(x)\le F_l(tx)$ for $0\le t\le1$ at all later steps.
Apply this bound at a maximizing $j$ in the last display.
Every coefficient is now $O({\mathfrak H}_w)$, proving the claim.

As in \eqref{eq:short}, the proxy controls both the gain and the
long-path risk, giving the unrestricted upper bound. For the moment
bound, use H\"older's inequality separately at $L=m$ and $L>m$.
At $L=m$ this gives the additional bound
$O(R^2(w+a_{k-1})^\zeta)$, and at $L>m$ it gives $O(R^2{\mathfrak D}_w^\zeta)$.
If $w\ge a_{k-1}$ the first is $O(R^2w^\zeta)$. Otherwise the
$L=m$ contribution is bounded by a constant times the last term
of \eqref{eq:bdmoment}, since ${\mathfrak D}_w\ge a_{k-1}$ and ${\mathfrak H}_w\ge a_m$.

For the lower bounds we may take $w\le1/2$. For $w\ge1/2$ all
previous lower constructions on the scheduled $m$ branch are
uniform and give the claimed orders. On the scheduled $k$ branch
the construction of Section~\ref{sec:estimate} at length $k$
gives the term $a_k$, including $k=1$ with an independent sign.
For $w>0$ use \eqref{eq:bdreserve} on the $k$ branch with a word
$y$ of length $m$ attaining $a_m$. On the scheduled $m$ branch
add to $\Tref_m$, only on $y$, a fair signed multiple of $z_{y_1}$
of amplitude
\[
               b\min\{1,\sqrt{a_m/w}\}.
\]
For a sufficiently small fixed $b$ both signs are in the hull by
the weight exchange of Section~\ref{sec:estimate}. The added risk
is at most $b^2 a_m G_y$ and the uniform cell law gives the second
term of ${\mathfrak T}_w$. For the moment bound replace $1$ in the amplitude
by $R w^{-1/q}$ and do not project the signed estimate. This gives
the middle term of \eqref{eq:bdmoment}. Indeed the baseline output
has norm at most $1-\delta$ for fixed $\delta>0$ after decreasing
$\gamma$ in Lemma~\ref{lem:gain}, and the added vector has $L^q$
norm at most $bR$. Take $b\le\delta$ and apply the triangle
inequality.

For the gain we construct a hull-valued procedure and a word $z$
of length at most $m+1$ with
\begin{equation}\label{eq:bdresH}
             R_P(D,T)\le \mathcal V_B+\eps/2-c_1 {\mathfrak H}_w G_z .
\end{equation}
If the maximum in \eqref{eq:bdH} is at most $a_m$, use
\eqref{eq:bdreserve} with a maximizing $m$-word. Otherwise let
$S,j$ attain that maximum, write its value as $h$ and put
$x=A_{S\setminus\{j\}}$. Use \eqref{eq:bdreserve} with the $m$-word
$y$ of representatives of $S\setminus\{j\}$. On the scheduled
$m$ branch add $a\ind_{C_m}v_j$ to $\Tref_m$, where $C_m$ denotes
agreement with $y$ and $wa=bh$. Before projection the weighted
risk increment is at most
\[
 w G_y\big(M^2a^2/d_j^2+2a\tau_j-2a p_j^\beta\big)
 \le (M^2 b^2+2b)xG_y-2bhG_z ,
\]
where $z$ appends the representative of $j$ to $y$. This follows
from the cross term of Lemma~\ref{lem:gain} at the last position.
Choose $b$ small enough to cover the positive terms with the
reserve and project. This proves \eqref{eq:bdresH}. The uniform
law gives the gain lower bound when ${\mathfrak H}_w$ exceeds a sufficiently
large fixed multiple of $\eps$. Otherwise use the fixed-vertex
procedure as in Section~\ref{sec:lower}, since $\mathcal V_B$ is bounded below.

Finally mix \eqref{eq:bdresH} in equal proportions with the perturbation
of Section~\ref{sec:bdpert} for which $\xi_l\gtrsim {\mathfrak D}_w$.
On replacement use lengths $l-1$ and $l-1+|z|$ with probability
$1/|z|$ on the latter, so that the mean remains $l$. Here $|z|\ge2$.
With output zero the risk bound for the perturbation is unchanged.
On the longer replacement, if the next $|z|$ cells after the
trigger form $z$, use instead a fair signed unit vector scaled by
\[
            b'\min\{R {\mathfrak D}_w^{-1/q},\sqrt{{\mathfrak H}_w/{\mathfrak D}_w}\}.
\]
This event has probability $\xi_lG_yG_z/|z|$ in the perturbation
procedure, with $y$ now its trigger. Since $\xi_l\asymp {\mathfrak D}_w$, the
extra risk is absorbed by \eqref{eq:bdresH} for small fixed $b'$.
Its contribution to the squared deviation at the uniform law gives
the final term of \eqref{eq:bdmoment}. The first procedure takes
values in the unit ball. In the perturbation procedure the output
before the signed addition has norm at most $1-\delta$, and the
added vector has $L^q$ norm at most $C b'R$. Thus each procedure
satisfies the moment restriction, even for $R=1$. Taking $q=2$
also proves the unrestricted lower bound.
\end{proof}

\begin{cor}[Moving budgets at any fixed finite configuration]\label{cor:bdrank}
Under \eqref{eq:center} with a fixed finite configuration,
Theorems~\ref{thm:boundaryD} and~\ref{thm:boundaryT} hold with
$a_i=t_i$ as defined in Section~\ref{sec:clas} and
\[
 {\mathfrak H}_w=t_m+\ind_{\{d\ge m+1\}}\sqrt{w t_m}.
\]
The constants can depend on $k$ and the configuration.
\end{cor}
\begin{proof}
All upper estimates in Section~\ref{sec:rankproof} are uniform
for $c\in[\sqrt{k},\sqrt{m}]$. In particular the zero cone of
$F_y$ is unchanged throughout this interval, and its transverse
lower bound at $c=\sqrt k$ remains valid because $M\ge0$. In \eqref{eq:bdone}, use the local
rank estimate for tuples of rank at most $k-1$. On a rank-$k$
tuple every repetition lowers rank, so the same mixture proves
the bound. Risk reserves on words of rank $s$ follow from
\eqref{eq:rankreserve}. For each required length $l$ use a word
of rank $\min(l,d)$. This proves the comparisons and supplies
the bounded-estimator construction.

If $d\le m$ the old proxy bound already gives $t_m$.
If $d\ge m+1$, use the signed arguments $e_i-e_o$ for a single
anchor $o$ in the coefficient proof of Theorem~\ref{thm:boundaryT}.
Each term with an anchor has rank at most $m$, so it costs
$O(t_m)$. On the signed arguments the same Cauchy--Schwarz bound
costs $O(\sqrt{(w+t_k)t_m})$, using \eqref{eq:localrank} for the
conditional second moments (take the uniform law on the selected
cells to bound each nonnegative word term). This gives the
claimed proxy upper bound.

For the extra term when $w\le1/2$ and $d\ge m+1$, use the
length-$k$ correction of rank $m$ to obtain a saving at least
$c_0 t_m G_m$ in the sense of \eqref{eq:bdreserve}, with $G_m$
now the independence probability of Section~\ref{sec:rankproof}.
If $w>0$ add $b\sqrt{t_m/w}\,C_m$ on the scheduled $m$ branch
before projection. Its weighted risk increment is at most
\[
              C b^2 t_m G_m-2b c_*\sqrt{w t_m}\,G_{m+1}
\]
by \eqref{eq:detgain}. Choose $b$ with $Cb^2\le c_0/2$. Since $G_m\ge G_{m+1}$ both
savings apply on any fixed independent $(m+1)$-word. Use that word for \eqref{eq:bdresH}. For the term $t_m$ alone
use an $m$-word of rank $\min(m,d)$ and the ordinary reserve,
including rank zero. This supplies the same input for the signed
long-branch construction and the moment proof. For $w\ge1/2$
the fixed-budget lower bounds are uniform, as before.
\end{proof}

\section{Several targets on one record}\label{sec:several}
Suppose a nonempty finite family of targets has separate estimates and separate
excess allowances $\eps_l\in[0,1/4]$. For each target assume that
the unit vectors on its boundary cells satisfy the hypotheses
of Theorem~\ref{thm:main}, including a center representation there.
Also allow interior cells where $1-\|z_i\|^2\ge\alpha>0$.
Use one design and one record for all targets. Refine the
partitions to common cells, keeping nonempty intersections in
the all-laws model and intersections of positive $\mu$-measure
in the dominated model. Call a word covered by target $l$ if all its positions are
boundary cells for that target. Define
\[
 b(y)=\min_{l\text{ covering } y} A^{(l)}_{S^{(l)}(y)}(\eps_l),\qquad
 b_*=\max_{|y|=r} b(y),\qquad \min\varnothing=1 .
\]
Here $S^{(l)}(y)$ uses only the groups of target $l$.

\begin{cor}\label{cor:many}
The individual minimax risks are $\mathcal V_B$. Over designs meeting all
the risk bounds, the supremum of each of the seven experimental
errors is comparable to $b_*$. The constants may also depend on
the number of common cells, the number of targets and $\alpha$.
In particular, every feasible design admits reversible extraction
with probability one if and only if every length-$r$ word is
covered by a target with zero allowance.
\end{cor}
\begin{proof}
For one target the reference risk is now $\mathcal V_B\E_P\|z(Y)\|^2$,
and restriction to its boundary gives the matching lower bound.
For a covered word the entire upper argument through
\eqref{eq:local} can be applied to laws supported on that boundary.
A boundary cell split by the refinement is handled by its arbitrary
conditional laws. Extend shorter words to length $r$ and use
monotonicity. This gives $|g_l|\lesssim b_*$ for $l<m$, using
the trivial bound one for uncovered words. To bound $h_m$,
the budget and the short-path bounds give
\[
 \PP_P(L>m)\le\E_P(L-m)_+
 \le\sum_{l<m}(m-l)\int g_l\,dP^{\otimes l}\lesssim b_* .
\]
Section~\ref{sec:record} now applies.

For the reverse bound take one maximizing word and one fixed
order for the replacement event $C_r$. If $b_*=0$ there is nothing
to prove. Each covering target can select its own order of the
positions for the hypothetical correction on the $m$ branch.
In \eqref{eq:correction} use agreement on the selected $l-1$
positions within the first $r$. The other positions remain
independent before replacement, and $C_r$ implies all these
agreements.

For a covering target let $p_{\rm in}$ be the probability of its
interior. Define the group scores to be zero on the interior.
The contrast identity \eqref{eq:dual} can then fail there by at most
$1+M/d_j$. Consequently \eqref{eq:cost} acquires at most
$C p_{\rm in}\sum_l a_l/d_{j_l}\le C' p_{\rm in}\gamma/(1-\gamma)$
in extra cost. Choose $\gamma$ small enough to cover this by
$\mathcal V_B\alpha p_{\rm in}/2$ from the reference risk.
For a noncovering target $G_r\le p_{\rm in}$ and no correction is
needed. A common replacement probability $\xi=c_* b_*$ with
sufficiently small fixed $c_*>0$ now works for all targets.
The two tests in Section~\ref{sec:change} on the common cells
give the lower bounds.

To see the last assertion, $A_S$ vanishes exactly when the
allowance vanishes, by \eqref{eq:F} and \eqref{eq:rec}. Thus $b_*=0$
is precisely the stated covering condition. In that case the
upper argument gives the reference masses exactly, and the
construction in Section~\ref{sec:record} works with $s=1$.
If $b_*>0$, the lower bound gives a strictly positive failure
probability for some feasible design.
\end{proof}

\begin{cor}[Different targets can use different faces]\label{cor:rankmany}
For fixed finite configurations, allow arbitrary boundary directions
satisfying \eqref{eq:center} on the boundary of each target.
Corollary~\ref{cor:many} holds with
\[
       b(y)=\min_{l\text{ covering }y}\eps_l^{\,2^{-d_l(y)}} ,
\]
where $d_l(y)$ is the projected rank for that target's boundary.
Keep the empty-minimum convention.
\end{cor}
\begin{proof}
Use \eqref{eq:localrank} on the boundary of each covering target.
For the reverse direction define $C_j$ to be zero if any of its
first $j$ points is interior, and define $G_j$ using independent
boundary projections only. In \eqref{eq:detgain} interior points
among the $j+1$ positions change the lower bound by at most
$C p_{\rm in}$ by boundedness of the correction. Orthogonality
on the first $j$ positions still holds. Hence \eqref{eq:rankreserve}
costs at most an additional $C'\gamma p_{\rm in}$, covered by the
interior slack for small $\gamma$. For zero allowance take the
uncorrected estimate. If that target covers the maximizing word
then $b_*=0$ and no lower construction is required. Otherwise
use the interior slack as in Corollary~\ref{cor:many}.
\end{proof}

\section{Arbitrary Hilbert images and distance from the sphere}\label{sec:hilbert}

Keep the two classes of laws in Section~\ref{sec:main}. Let $z$ be
measurable into a real separable Hilbert space. Assume that the
smallest enclosing ball of its range has center zero and radius one,
using the essential range in the dominated model. Any bounded image
of positive radius can be translated and rescaled this way.
All suprema over points or tuples below are essential suprema for
$\mu$ or its product measures in that model. Write
\[
 d(x)=1-\|z(x)\|^2,\quad \zeta_A=\sup_{x\in A}d(x),\quad
 \zeta=\zeta_E,\quad
 R_0(P)=R_P(D_*,\Tref_{L_*})=\mathcal V_B\E_P\|z(Y)\|^2 .
\]
The last identity follows by expanding the square and using
\eqref{eq:c}. The hull constraint now uses the closed convex hull
of the corresponding range. No assumption is made on the existence of points
of norm one or a law of mean zero. In the dominated model we may
take $z$ to have values in its essential range everywhere. By
separability the exceptional set is $\mu$-null, so changing $z$
there affects no admissible law, even on the entire sequence of
potential observations.

\begin{theorem}[Uniform bounds and sharp dependence on the radial deficit]
\label{thm:hilbert}
The minimax risk is $\mathcal V_B$. Put $t=\eps+\zeta^2$ and
$a_k=t^{2^{-k}}$. For every $(D,T)\in\cA_\eps$, $0\le\eps\le1/4$,
\begin{align*}
 \Delta(D,D_*)&\lesssim_B a_r
                   &&\text{for each of the seven errors},\\
 \sup_P\E_P\|T-\Tref_L\|^2&\lesssim_B a_m
                   &&\text{if $\|T\|\le1$},\\
 \sup_P(\mathcal V_B-R_P(D,T))&\lesssim_B a_{m+1},&
 \sup_P\E_P\|T-\Tref_L\|^2&\lesssim_B a_{m+1}.
\end{align*}
With the moment constraint of Theorem~\ref{thm:moment}, the last
bound improves to a constant times
\[
             a_m+\min\{a_{m+1},R^2 a_r^{1-2/q}\}.
\]
At $q=2$ the factor with exponent zero is one, and at $q=\infty$
we take $1/q=0$. The comparison constants depend only on $B$,
uniformly in $q$ and $R$.
All orders are attained in the worst case over images with prescribed
$\zeta\in[0,1]$, even on finite spaces of size $m+4$.
The lower bound for improvement holds also with $R_0(P)$ replacing
$\mathcal V_B$. The first three lower bounds allow the hull constraint.
\end{theorem}

The bounds apply, for example, to the unit coordinate vectors of
$\ell^2$. Their averages over the first $n$ coordinates have norm
$n^{-1/2}$, so the smallest ball is the unit ball, although every
probability law on these vectors has nonzero mean.

\subsection{Testing finitely many parts of the image}

The following local bounds are useful when several targets share the
same record. On the right of \eqref{eq:localH}, use
$a_k(A)=(\eps+\zeta_A^2)^{2^{-k}}$. The risk and budget assumptions
remain global. For every measurable $A$ supporting an admissible law,
\begin{align}
 \sup_{P(A)=1}D_i(P)&\lesssim_B a_r(A)\quad(1\le i\le m),\notag\\
 \sup_{P(A)=1}\E_P[\ind_{\{L\le m\}}\|T-\Tref_L\|^2]
    &\lesssim_B a_m(A),&
 \sup_{P(A)=1}D^\dagger(P)&\lesssim_B a_{m+1}(A).
 \label{eq:localH}
\end{align}
Here $D_i,D^\dagger$ are given by the same sampling formulas as in
Sections~\ref{sec:mix} and~\ref{sec:record}, with the actual target.

\begin{proof}[Proof of the upper bounds]
For arbitrarily small $u>0$ there is a finite mixture of admissible
laws, with weights $\nu_i>0$, whose component means $z_i$ satisfy
\begin{equation}\label{eq:contactH}
       \left\|\sum_i\nu_i z_i\right\|\le u,\qquad
       \sum_i\nu_i\|z_i\|^2\ge1-2u .
\end{equation}
Indeed the closed convex hull of the range restricted to $d\le u$
contains zero, using the essential range on this set when appropriate.
Otherwise its nearest point $v$ to zero satisfies
$\ip{v}{z}\ge\|v\|^2$ there. Moving the center to $s v$ for small
$s>0$ reduces the squared radius uniformly on that set, and the
remaining points have slack $u$. This contradicts minimality.
Approximate zero by a finite convex combination, to accuracy $u/2$.
In the dominated model realize each chosen vector to accuracy $u/2$
by conditioning on a small neighborhood within $d\le u$.
Each component can thus have image diameter at most $u$, so its
mean has squared norm at least $1-u-u^2$ by the variance identity.
This proves \eqref{eq:contactH} and places zero in the closed hull.

To these background labels append $k$ test labels, $1\le k\le m+1$.
Each denotes an arbitrary admissible law supported on $A$ with image
diameter at most $u$. Again let its vector be its conditional mean.
In fact $1-\|z_i\|^2=\E_i d(Y)+\E_i\|z(Y)-z_i\|^2\le\zeta_A+u^2$
for these labels.
Draw the probabilities $p$ of all labels from a Dirichlet law with
parameter vector
\[
                c\big((1-kh)\nu,h,\ldots,h\big),
                   \qquad 0<h\le h_0(B).
\]
Take $kh_0\le1/2$. Conditional on $p$, draw labels independently
and use their given laws to generate the observations. Labels may
overlap in observation space. They are revealed only for the posterior
calculation. The true target of this mixture is $\theta(p)=\sum p_i z_i$.
Write $\vartheta_h$ for its prior mean, $\bar T_n$ for the sum of
the first $n$ label vectors divided by $n+c$, and
\[
  \mathcal W_0(p)=\sum_i p_i\|z_i\|^2-\|\theta(p)\|^2,\qquad
  U_0=T-\bar T_L .
\]
We have $\|\bar T_n-\Tref_n\|\le u$ and
$\|\vartheta_h\|\le u+kh$.

The posterior parameters are the prior parameters plus the label
counts, since all further conditional factors are free of $p$.
The Dirichlet first and second moments give \eqref{eq:post} with
the label sum and $\mathcal W_0$. More explicitly, for normalized posterior
parameters $b_i'$ and posterior total $c+n$,
\[
 \E_h(\mathcal W_0\mid\mathcal R,\text{labels})=
 \frac{c+n}{c+n+1}
 \left(\sum_i b_i'\|z_i\|^2-\left\|\sum_i b_i'z_i\right\|^2\right).
\]
The ideal reference $(D_*,\bar T_{L_*})$ has risk
$\mathcal V_B\sum_i p_i\|z_i\|^2$ in this augmented experiment.
By the posterior variance comparison in \eqref{eq:curvature} any
procedure has worst risk at least
$\mathcal V_B(1-2u-kh)-\|\vartheta_h\|^2$. Letting $u,h$ decrease to zero
proves minimaxity.

Use $\mathcal X_0$ as in \eqref{eq:X} with $U_0,\mathcal W_0$ in place of $U,\mathcal W$.
The same comparison retaining the square now gives
\begin{equation}\label{eq:HilbX}
 \mathcal X_0+\E_h s\le\eps+\mathcal V_B(2u+kh(\zeta_A+u^2))
       +2c\,\E_h\frac{\ip{\vartheta_h}{U_0}}{L+c}.
\end{equation}
After $m$ potential labels the normalized posterior parameters
contain the background distribution $\nu$ with weight at least
$c/(2(c+m))$. Its variance is bounded below by \eqref{eq:contactH}.
Thus the displayed posterior expectation is bounded below uniformly,
and \eqref{eq:long} holds with $\mathcal X_0,\mathcal W_0$. In \eqref{eq:proxy} the
multiplier of $\PP_p(L>m)$ in the second line is still
$1-\|\theta(p)\|^2$. In particular $D^\dagger$ remains nonnegative
and $\E_h D^\dagger\le\E_h s+C_B \mathcal X_0$.

For a potential word of length $m$, let $j$ count its distinct test
labels and let $y$ be the subword of background labels. The word
probability is comparable, with constants depending only on $B$, to
$h^j$ times the predictive probability of $y$ under
$\operatorname{Dir}(c\nu)$. Indeed a visited test label contributes
a rising factorial $(ch)_b\asymp_B h$ for $1\le b\le m$.
For a background label the ratio
$(c(1-kh)\nu_i)_b/(c\nu_i)_b$ lies between $2^{-b}$ and one.
The denominators depend only on the lengths and $c$.
Define $\mathcal Y_j$ by summing the conditional expectations of
$\ind_{\{L\le m\}}\|U_0\|^2$ on these words with just the fixed
background probabilities as weights. These weights have bounded
sum since the positions and names of the test labels have only
boundedly many choices. Consequently Cauchy--Schwarz on short
paths, and absorption of the long paths as in \eqref{eq:long},
give, for $Z=\mathcal X_0+\E_h D^\dagger$ and $u\le h$,
\[
 \sum_{j=0}^k h^j\mathcal Y_j\lesssim_B Z
    \lesssim_B \eps+u+h\zeta_A+h\sum_{j=0}^k h^j\sqrt{\mathcal Y_j}.
\]
Apply Lemma~\ref{lem:levels} with allowance $\eps+u$ at
$h_j=(\eps+u+\zeta_A^2)^{2^{-j-1}}$.
For small $\eps+u+\zeta_A^2$ these levels lie in $[u,h_0]$,
and $Z(h_k)\lesssim_B h_k^{k+2}$.

It remains to pass to the face $F$ supported on the test labels,
with constants independent of the number of background labels.
For any nonnegative polynomial $D$ of degree at most $m+1$,
\begin{equation}\label{eq:HilbFace}
             \E_h[\mathcal W_0 D]\gtrsim_B h^k\sup_F D .
\end{equation}
Write $p=(s_0 q,s_1,\ldots,s_k)$. Dirichlet aggregation gives
independent vectors $q\sim\operatorname{Dir}(c(1-kh)\nu)$ and
$s\sim\operatorname{Dir}(c(1-kh),ch,\ldots,ch)$.
On $s_i\ge1/(2(k+1))$ the latter density is bounded below by
a constant times $h^k$, by the Dirichlet normalizing constant.
For fixed $q$ the integral of $D$ there controls $\sup_F D$
by norm equivalence in $k$ variables, as in Lemma~\ref{lem:face}.
On this region $\mathcal W_0(p)\ge s_0^2 \mathcal W_0(q)$, using background
vectors alone on the right. Its background expectation satisfies
\[
 \E_h \mathcal W_0(q)=\frac{c(1-kh)}{1+c(1-kh)}
   \left(\sum_i\nu_i\|z_i\|^2-
     \left\|\sum_i\nu_i z_i\right\|^2\right)\gtrsim_B1 .
\]
This proves \eqref{eq:HilbFace}, which also holds without the
weight as $\mathcal W_0\le1$.

Apply \eqref{eq:HilbFace} at $h_k$ to the three nonnegative
polynomials $D_i$ ($i\le m$), the short-path expectation with
$U_0$, and $D^\dagger$, using $k=r,m,m+1$, respectively.
Each is bounded on its test face by $C_B h_k^2$.
Returning to the true short-path expectation costs at most a factor
two and $2u^2$. For levels outside the small-parameter range,
the same bounds follow directly from the budget, the risk bound
and $\|\theta\|,\|\Tref_L\|\le1$.

Finally partition $A$ into countably many sets of image diameter at
most $u$, by separability. For any $P$ supported on $A$, use its
conditional laws on the positive-mass pieces as test laws.
Each actual quantity is the diagonal integral of a symmetric kernel
on $k$ draws, by padding lower degrees with unused draws and
symmetrizing. For example, put $T'=\ind_{\{L\le m\}}T$, taking
zero whenever the procedure has yet to stop after $m$ draws.
Before symmetrization the kernel for $D^\dagger$ is the average
over the random seed of
\[
 \mathcal V_B+\eps+\ind_{\{L>m\}}-\|T'\|^2+
 \ip{2T'-z(Y_1)}{z(Y_{m+1})}.
\]
Independence of the last draw gives exactly \eqref{eq:proxy}.
The kernels are integrable under $P^{\otimes k}$ by the risk bound. Polarization as in
Section~\ref{sec:record} controls each mixed integral by the
diagonal bound times $\sum_{b=1}^k\binom{k}{b}b^k/k!$, since
each average uses at most $k$ test laws. Average over the pieces
and let $u$ decrease to zero. This gives \eqref{eq:localH}.
With $A=E$, the remainder of Section~\ref{sec:record} gives all
the asserted upper bounds. For $t>1$ it suffices to bound the
squared deviation in expectation by $2(\mathcal V_B+\eps)+8$, since
$\|\theta(P)-\Tref_L\|\le2$.
\end{proof}

\subsection{One sharp family for every radial deficit}

\begin{proof}[Proof of sharpness in Theorem~\ref{thm:hilbert}]
Use the $m+4$ distinct vectors
\[
           \pm e_0,\quad e_1,\ldots,e_{m+1},\quad
           z_*=\sqrt{1-\zeta}\,e_{m+2}
\]
for orthonormal $e_i$. The antipodal pair fixes the ball.
Let $x_j=\max(\eps,\zeta^2)^{2^{-j}}$, so $x_j\asymp a_j$.
The case $x_0=0$ is immediate. Set $b=0$ if $\eps\ge\zeta^2$
and $b=1$ otherwise. Use the word $e_1,\ldots,e_{m+1}$, replacing
its first letter by $z_*$ if $b=1$. Write $C_j$ for agreement
through position $j$, $G_j=\PP_P(C_j)$ and $\mathcal W_j=x_jG_j$, with
$G_0=1$. Keep the reference design. On the scheduled $m$ branch
add to $\Tref_m$ the correction
\[
                  H=\lambda_0\sum_{j=b+1}^{m+1}
                  x_j\ind_{C_{j-1}}e_j .
\]
Only $m$ draws are needed. For $\lambda_0>0$ sufficiently small,
this uses at most half the weight $c/(m+c)$ on zero in the
reference estimate. Thus the outputs lie in the hull and have
norm at most $1-\delta$ for some $\delta>0$ depending only on $B$.

Put $\kappa_0=2c/(m+c)$, $a=w(m+1)\lambda_0^2$ and
$d_0=w\kappa_0\lambda_0$. Since the preceding letters are
orthogonal to $e_j$, the calculation in \eqref{eq:cost} gives
\begin{equation}\label{eq:radialcost}
 R_P(D_*,T)-R_0(P)
       \le\sum_{j=b+1}^{m+1}\big[a \mathcal W_{j-1}-d_0 \mathcal W_j\big].
\end{equation}
Here $x_j^2=x_{j-1}$. Choose $a\le d_0/2$ and $d_0\le\min(1,\mathcal V_B)$
by reducing $\lambda_0$. For $b=0$ we have $\mathcal W_0=\eps$, while
for $b=1$ we have $\mathcal V_B-R_0(P)=\mathcal V_B\zeta P\{z(Y)=z_*\}=\mathcal V_B \mathcal W_1$.
Collecting terms gives a simultaneous bound
\[
          R_P(D_*,T)\le \mathcal V_B+\eps-\frac{d_0}{2}
                                \sum_{j=1}^{m+1} \mathcal W_j .
\]
At the uniform law the last negative term of \eqref{eq:radialcost}
has magnitude $d_0 x_{m+1}(m+4)^{-(m+1)}$, whereas the positive
terms sum to at most $(m+1)a x_{m+1}$. Taking $\lambda_0$ small
enough therefore gives the desired improvement over $R_0(P)$.

The following modifications are made separately, each with a
sufficiently small constant $\xi>0$ depending only on $B$.
On the scheduled $m$ branch and $C_m$, report $-e_0$ with
probability $\xi x_m$. This costs at most $4w\xi \mathcal W_m$ in risk.
The distance of this report from $\Tref_m$ is at least
$c/(m+c)$, giving squared deviation of order at least $x_m$
at the uniform law.

For the experimental errors use the scheduled $m$ branch and
$C_r$. With probability $\xi x_r$ replace $m$ by $r$ or $m+1$,
with respective probabilities $3/4$ and $1/4$, and return zero
on replacement. The expected length can only decrease. Coupling
to the corrected rule before replacement bounds the extra risk
by $w\xi \mathcal W_r$. In the two tests of Section~\ref{sec:change},
subtract the $3:1$ weighted average of the success probabilities
with zero and two new draws from that with one new draw.
The differences are $3/16$ and $-3/128$, respectively. Since
each hypothesis gives the prefix probability at least
$(4(m+4))^{-r}$, both binary comparisons, hence all seven
errors, have the required lower bounds.

For the moment bound we use a variant of the construction in
Section~\ref{sec:momentproof}. The simultaneous savings at $r$
and $m+1$ allow us to use the same correction $H$ throughout.
On the long replacement and $C_{m+1}$ report a vector of norm
\[
       A=b_1\min\{R x_r^{-1/q},\sqrt{x_{m+1}/x_r}\},
             \qquad 0<b_1\le1 ,
\]
choosing its sign so that its inner product with $\Tref_{m+1}$
is nonpositive. This event has probability $w\xi x_rG_{m+1}/4$.
The additional risk is bounded by this probability times
$2A^2+2$, hence by $w\xi(1+b_1^2)\mathcal W_{m+1}/2$.
All other reports have norm at most $1-\delta$. For finite $q$
the moment is at most $(1-\delta)^q+\xi b_1^qR^q\le R^q$
if $(1-\delta)^2+\xi b_1^2\le1$. For $q=\infty$ use $A\le R$.
At the uniform law the squared deviation is at least a constant
times $x_r A^2$. Taking the larger of this bound and the one
from the bounded construction gives the asserted sum up to a
constant. Taking $q=2$ and $R=2$ gives the unrestricted order.
\end{proof}

\subsection{Which conclusions require an exactly spherical image?}

For a nonempty finite family of normalized targets $z_l$ let
$d_l=1-\|z_l\|^2$, $\zeta_l=\sup_x d_l(x)$, and
$\bar\eps=\max_l\eps_l$. Define
\[
       \rho_* = \sup_{x_1,\ldots,x_r}
                    \min_l\max_{1\le j\le r}d_l(x_j).
\]
As before, the design is shared and the estimates are separate.

\begin{cor}[Exact criteria without a gap]\label{cor:nogap}
Under the simultaneous risk constraints, each experimental error
satisfies
\[
  c_B\rho_*\ \le\ \sup\Delta(D,D_*)\ \le\ C_B(\bar\eps+\rho_*^2)^{2^{-r}} .
\]
Thus all seven suprema tend to zero with the allowances precisely
when each $r$-tuple lies on the sphere of at least one common
target, up to the stated null sets.

For an individual target $l$, let $J_l$ denote any one of the
three suprema over simultaneously admissible procedures and laws
of
\[
 \E_P\|T_l-\Tref_{L,l}\|^2,\qquad
 R_{0,l}(P)-R_{P,l},\qquad \mathcal V_B-R_{P,l},
\]
where $R_{P,l}$ is the risk for $l$ and $R_{0,l}(P)$ its actual
reference risk. For $0\le\eps_l\le1/4$,
\[
        c_B\zeta_l\le J_l\le
              C_B(\eps_l+\zeta_l^2)^{2^{-(m+1)}} .
\]
Each supremum tends to zero as $\eps_l$ tends to zero precisely
when $\zeta_l=0$, uniformly over the other nonnegative allowances.
All the bounds in this corollary also hold when each estimate
is restricted to its closed hull.
\end{cor}

\begin{proof}
For any $v>\rho_*$ set $A_l=\{d_l\le v\}$.
The rectangles $A_l^r$ cover the domain up to null sets, hence so
do $A_l^j$ at each shorter length $j$. On each $A_l$ use
\eqref{eq:localH}, \eqref{eq:diff} and polarization to bound
$|g_j|$ for $j<m$ by $C_B(\bar\eps+v^2)^{2^{-r}}$ on $A_l^j$.
Use only sets supporting an admissible law. The budget controls
continuation beyond $m$ exactly as in Corollary~\ref{cor:many}.
Let $v$ decrease to $\rho_*$.

If $\rho_*>0$, partition the space by the finitely many indicators
$\ind_{\{d_l>\rho_*/2\}}$. There is an admissible cell word of
length $r$ on which every target has at least one specified position
of deficit greater than $\rho_*/2$. Its probability $G_r$ thus
satisfies $\mathcal V_B\E_P d_l\ge \mathcal V_B\rho_*G_r/2$ for every $l$.
Starting from the reference rules, apply the replacement of
Section~\ref{sec:change} on this word with probability $c_B'\rho_*$
and return zero for every estimate on replacement. This preserves
all risk bounds with zero allowances. For the binary tests one
needs only the cells visited by the word, adding one other cell if
there is only one visited cell. Such a cell exists by minimality of
the balls. Assign both hypotheses zero mass outside these at most
$r+1$ cells. The binary lower bounds then depend only on $B$.

Finally suppose $\zeta_l>0$ and let $A=\{d_l>\zeta_l/2\}$.
Choose an admissible $P_*$ mixing in equal proportions a law on
$A$ and a law on its complement with variance of $z_l$ at least
$1/2$. The latter exists by \eqref{eq:contactH} with $u$ sufficiently
small, using the construction on $d_l\le u$.
Retain $D_*$ and all other reference estimates. On the scheduled
$m$ branch with $Y_1\in A$, replace the estimate for $l$ by
$\theta_l(P_*)$ with probability $\mathcal V_B\zeta_l/8$.
For any $P$ the extra cost is at most
$4(\mathcal V_B\zeta_l/8)P(A)\le \mathcal V_B\E_P d_l$.
At $P_*$ the squared deviation and the improvement over the actual
reference risk both equal
\[
 \frac{w \mathcal V_B\zeta_l}{8}\,
 \E_{P_*}\!\left[\ind_{\{Y_1\in A\}}
       \|\Tref_{m,l}-\theta_l(P_*)\|^2\right]\gtrsim_B\zeta_l .
\]
Indeed the last $m-1$ observations contribute their conditional
variance, with $\operatorname{Var}_{P_*}(z_l)\ge1/4$.
Since $R_{0,l}(P_*)\le \mathcal V_B$, this proves all three lower bounds.
The three upper bounds follow by applying Theorem~\ref{thm:hilbert}
to $l$ alone and using $R_{0,l}(P)\le \mathcal V_B$ for every $P$.
\end{proof}

\section{Estimating a whole distribution function}\label{sec:wholecdf}
For a law on $[0,1]$ write $F_P(t)=P(Y\le t)$. Take any fixed
probability measure $\Lambda$ on $(0,1)$, extended to $[0,1]$
by giving both endpoints mass zero. Consider the loss
\[
                 \int(\widehat F(t)-F_P(t))^2\,d\Lambda(t).
\]
Allow either all laws or all laws with Lebesgue densities. The
estimate is a measurable $L^2(\Lambda)$-valued report admitting
a distribution function on $[0,1]$ as a representative. Equalities
of estimates refer to equality in $L^2(\Lambda)$.
This is an integrated loss against a fixed measure. In particular
the weight does not depend on $P$.

\begin{theorem}[Distribution functions]\label{thm:cdf}
The minimax risk is $\mathcal V_B/4$. On $0<t<1$ the reference estimate at
the actual length is
\begin{equation}\label{eq:cdfref}
 \widehat F_L^0(t)=
       \frac{\sum_{i=1}^L\ind_{\{Y_i\le t\}}+c/2}{L+c}.
\end{equation}
Let $p$ be the number of distinct support points of $\Lambda$,
possibly infinite. Put $d=p-1$ with $d=\infty$ for infinite support.
For $0<\eps\le1/16$, over procedures with worst risk at most
$\mathcal V_B/4+\eps$, the sharp orders are
\begin{align*}
 \sup\Delta(D,D_*)&\asymp \eps^{\,2^{-\min(d,m-1)}},\\
 \sup\sup_P\E_P\|\widehat F-\widehat F^0_L\|^2_{L^2(\Lambda)}
      &\asymp \eps^{\,2^{-\min(d,m)}},\\
 \sup\sup_P(\mathcal V_B/4-R_P)&\asymp \eps^{\,2^{-\min(d,m+1)}} .
\end{align*}
Here $\Delta$ is any of the seven errors. Constants may depend
on $B,\Lambda$. For the joint distribution function on $[0,1]^a$,
$a\ge1$, with Lebesgue weight, the same results hold with
$d=\infty$ and componentwise comparison in \eqref{eq:cdfref}.
In this case constants may depend on $B$ and $a$.
\end{theorem}
\begin{proof}
Use $z(x)(t)=2\ind_{\{x\le t\}}-1$ in the appropriate $L^2$ space.
It has norm one and the two opposite constant functions belong
to the closure of its range, also for densities by approaching
the lower and upper corners. The normalized report $2\widehat F-1$
lies in the unit ball, and both risk and squared deviation in
the original units equal their normalized counterparts divided
by four. In every dimension the reference distribution is
\[
       \frac{\sum_{i=1}^L\delta_{Y_i}
                  +(c/2)(\delta_{\bot}+\delta_{\top})}{L+c},
\]
where $\bot,\top$ are the lower and upper corners. Its distribution
function satisfies \eqref{eq:cdfref} everywhere except at $\top$,
where its value is one.

For $p<\infty$ the $p+1$ univariate step
vectors form a simplex, since consecutive differences are nonzero
on single, distinct atoms. Every cell between successive cuts,
including the two end cells, has positive length. Thus every
simplex point is attained as a mean even with densities.
Hull-valued reports can be realized measurably by their barycentric
weights on fixed representatives of the cells.
Monotonicity implies that a zero mean uses only the two constant
vectors, with equal weights. Thus $d=p-1$ in Theorem~\ref{thm:rank}.

For infinite support Theorem~\ref{thm:hilbert} gives the upper
bounds and the minimax risk. For the lower bounds choose $m+1$
ordered pairs of closed intervals $J_j^-,J_j^+$ inside $(0,1)$,
all pairwise separated and of positive $\Lambda$ mass, with
$J_j^-$ to the left of $J_j^+$. For instance, choose $6(m+1)$
distinct interior support points in increasing order and use the
intervals spanned by successive triples. Denote the open gap
within pair $j$ by $E_j$. Put
\[
 v_j(t)=\frac12\left(
 \frac{\ind_{J_j^+}(t)}{\Lambda(J_j^+)}
 -\frac{\ind_{J_j^-}(t)}{\Lambda(J_j^-)}\right).
\]
Then $\ip{v_j}{z(x)}$ is nonnegative everywhere, equals one on
$E_j$ and vanishes on every other chosen gap. On the cube use
the boxes $J_j^\pm\times(1/2,1]^{a-1}$ in the same formula,
with their Lebesgue volumes in the denominators. The univariate
score at $x_1$ is multiplied by
$\prod_{i=2}^a\min\{1,2(1-x_i)\}$. Use the events $x_1\in E_j$
and $x_i<1/2$ for $i\ge2$, so the scores there are again one for
the matching index and zero for the others. In both settings the
events are disjoint and each supports a density.

For $k\in\{r,m,m+1\}$ let $C_j$ denote agreement with the first
$j$ events in order and $G_j=\PP_P(C_j)$, with $G_0=1$.
Take $0<u\le\eps$, $x_j=u^{2^{-j}}$ and add to the normalized
reference on the scheduled $m$ branch
\[
           \lambda\sum_{j=1}^k x_j\ind_{C_{j-1}}v_j .
\]
The earlier events have zero score in direction $v_j$, and
$\ip{v_j}{\theta(P)}$ is at least the probability of event $j$.
As in \eqref{eq:cost}, the normalized risk increment is at most
\[
 w\sum_{j=1}^k\left[
 (m+1)\lambda^2\max_i\|v_i\|^2 x_{j-1}G_{j-1}
       -\frac{2c\lambda}{m+c}x_jG_j\right].
\]
For fixed sufficiently small $\lambda>0$, each positive term
after the first costs at most half the preceding saving, and the
first costs at most $u$. The normalized risk is therefore at most
$\mathcal V_B+u-\gamma x_kG_k$ for a fixed $\gamma>0$.

Projection onto the closed hull cannot increase risk. We still
need estimates represented by actual distribution functions.
For example, for $\Lambda=(\mathrm{Leb}+\delta_{1/2})/2$
the distribution functions of point masses at $1/2+1/n$,
$n\ge3$, converge in $L^2(\Lambda)$ to $\ind_{\{t>1/2\}}$.
An equivalent distribution function would have to vanish at
$1/2$ by the atom and equal one there by right continuity.
In both settings a countable dense family in the normalized
hull is provided by rational mixtures at rational locations,
including the corners. Indeed, approximate each location from
below in every coordinate and apply dominated convergence.
Select the first member within $u/4$ of the projection. The
selection is measurable and increases normalized risk by at most
$u$, since reports and targets lie in the unit ball. Returning
to the original units gives
\[
          R_P\le \mathcal V_B/4+u/2-(\gamma/4)x_kG_k .
\]

For $k=r$ take $u=\eps$ and apply the $3:1$ length replacement
from Section~\ref{sec:hilbert} on the scheduled $m$ branch and
$C_r$, with probability $\xi x_r$. On replacement report the
distribution function of the point mass at $\bot$. The extra
risk is at most $w\xi x_rG_r$, covered for small fixed $\xi>0$.
Split the $m+1$ events into two nonempty classes and use the
same binary tests with common within-event densities. This gives
all seven lower bounds. For $k=m$ use the same switch on $C_m$
with probability $\xi x_m$, keeping the length $m$. The report
is then one everywhere and differs from \eqref{eq:cdfref}
by at least $c/(2(m+c))$ almost everywhere. Under the uniform
mixture of the $m+1$ event laws, $G_j=(m+1)^{-j}$, giving the
required lower bound on squared deviation. Finally, for $k=m+1$
at this same law, without a switch, the improvement is at least
\[
        (\gamma/4)(m+1)^{-k}u^{2^{-k}}-u/2 .
\]
Taking $u$ to be a sufficiently small fixed multiple of $\eps$
makes this at least a positive constant times $\eps^{2^{-k}}$
throughout the stated range.
\end{proof}

For instance, take squared error integrated over the unit interval
and $B=2$. The optimal risk is $1/[4(1+\sqrt{2})^2]$. A worst-case
risk excess of order $\eps$ permits record errors of order
$\sqrt\eps$, squared changes in the reported curve of order
$\eps^{1/4}$ and improvements at particular distributions of order
$\eps^{1/8}$. All three are attainable even when the data must
have a density. The two latter examples keep the reference sampling
design.

\section{A geometric formula for the first budget range}\label{sec:radius}
For $1<B\le2$ the experimental error has an intrinsic description.
It needs neither a choice of center weights nor a decomposition
into groups. The constants in Theorem~\ref{thm:radius} depend only on $B$.

Allow any measurable unit-vector map $z$ into a separable real
Hilbert space. Keep either class of laws from Section~\ref{sec:main}.
Let $K$ be the closed convex hull of the range of $z$, using the
essential range under $\mu$ in the dominated model. Equivalently,
$K$ is the closure of the possible means. Indeed, each point of
the essential range can be approximated by conditioning on its
neighborhoods, and the class of laws is convex. Assume $0\in K$.
Use $K$ for the output constraint in $\cA_\eps^{\rm hull}$.
For a unit vector $u$ write $h(u)=\sup_{a\in K}\ip{u}{a}$. Set
\begin{equation}\label{eq:radius}
  C_K(s)=\sup_{\|u\|=1}
          \frac{h(u)+h(-u)}{s+h(-u)},\qquad
  A_K(\eps)=\eps C_K(\sqrt\eps).
\end{equation}

\begin{theorem}[Support function formula]\label{thm:radius}
Let $1<B\le2$ and $0<\eps\le1/4$. The minimax risk is $\mathcal V_B$.
For each of the seven experimental errors,
\[
 \sup_{(D,T)\in\cA_\eps^{\rm hull}}\Delta(D,D_*)
 \asymp_B
 \sup_{(D,T)\in\cA_\eps}\Delta(D,D_*)
 \asymp_B A_K(\eps).
\]
A single design with finite randomization and a hull-valued
estimate attains all seven lower bounds. In the finite model put
\begin{equation}\label{eq:radiuscell}
 \pi_i^\circ=\max\Big\{p_i:p\text{ a probability vector},\
                    \Big\|\sum_jp_jz_j\Big\|\le\sqrt\eps\Big\}.
\end{equation}
Then $A_K(\eps)=\eps/\min_i \pi_i^\circ$. For each cell $i$ the
supremum of $|b_1-\omega_1|$ over that cell and over procedures
in either class is of order $\eps/\pi_i^\circ$. Use the essential
supremum over the cell in the dominated model. For each $i$ a
hull-valued rule realizes the lower bound throughout that cell.
\end{theorem}

\begin{proof}
Put $s=\sqrt\eps$ and $t=1/C_K(s)$. The range contains a unit
vector (in the dominated case the essential range does), so
$1<C_K(s)\le1/s$. For $a\in K$ and $0\le v\le1$, the distance of
$va+(1-v)K$ from zero is at most $s$ exactly when
\begin{equation}\label{eq:sepradius}
 v\big(\ip{u}{a}+h(-u)\big)\le s+h(-u)
                      \qquad(\|u\|=1).
\end{equation}
Necessity follows by taking inner products. For sufficiency,
if the distance exceeded $s$, the direction of the nearest point
would violate the inequality. Thus $t$ is the largest $v$ working
for every $a\in K$. In the finite case it suffices to check the
listed points $z_i$, allowing repetitions, and the largest $v$ for $z_i$
is precisely $\pi_i^\circ$.

\smallskip\noindent
\emph{Upper bound.}
Minimaxity follows from Theorem~\ref{thm:hilbert}. Here $m=2$, so
the nonnegative function
\[
 G(P)=D_1(P)+D_2(P)=3\PP_P(L=0)+\PP_P(L=1)-(1-w)
\]
is affine in $P$. We first prove the estimate
\begin{equation}\label{eq:centerradius}
 G(P_0)\lesssim_B \eps+\|\theta(P_0)\|^2
            \qquad\text{if }\|\theta(P_0)\|\le3/4 .
\end{equation}
For $0<\delta<1/16$ approximate $P_0$ by a finite mixture
$P'=\sum_i\lambda_i Q_i$ with positive weights, so that
\[
 \|\theta(P')-\theta(P_0)\|\le\delta,\quad
 |G(P')-G(P_0)|\le\delta,\quad \|\theta(Q_i)\|\ge1-\delta.
\]
Indeed, partition the range into countably many measurable pieces
of diameter at most $\delta$, condition on the preimages of
finitely many pieces and renormalize. The discarded probability
can be arbitrarily small, and $G$ is bounded and affine.

Normalize the component means to unit vectors $y_i$. Under
$P_p=\sum_i p_iQ_i$ the target $\theta_y=\sum_i p_i y_i$ differs
from $\theta(P_p)$ by at most $\delta$, so the risk for $\theta_y$
is at most $R_\delta=(1+\delta)(\mathcal V_B+\eps)+\delta+\delta^2$.
Write $o=\sum_i\lambda_i y_i$, $g_i=G(Q_i)$ and $\bar g=G(P')$.
Thus $\|o\|\le7/8$. On the linear span of the features
$f_i=(y_i-o,g_i-\bar g)$ use the prior
\[
 Z(\xi)=\sum_i\exp\ip{\xi}{f_i},\qquad
 p_i=\exp\ip{\xi}{f_i}/Z(\xi),\qquad
 \pi(\xi)\propto Z(\xi)^{-c}.
\]
The positive weights $\lambda_i$ center the features at zero.
Their convex hull therefore contains a relative ball about zero
and the density has exponential tails. Integrating its gradient
gives $\E\theta_y=o$ and $\E G(P_p)=\bar g$. The extra coordinate
ensures this last identity even if some $y_i$ coincide.

Reveal the sampled labels for the posterior calculation only.
Apply Lemma~\ref{lem:post} to the first coordinate, translated by
$o$, and put $\mathcal W=1-\|\theta_y\|^2$. The integrated risk is at least
$\E[\mathcal W/(L+c)]$. At the empty word and after the first potential
label $I$ the same identities give
\begin{align*}
 \E \mathcal W&=\frac{c}{c+1}(1-\|o\|^2),\\
 \E(\mathcal W\mid I=i)&=\frac{c+1}{c+2}
    \left(1-\left\|\frac{co+y_i}{c+1}\right\|^2\right)\ge b_c>0,
\end{align*}
where $b_c$ depends only on $c$. Hence
$\E[\mathcal W G(P_p)]=\E[\mathcal W g_I]\ge b_c\bar g$ since $g_i\ge0$.
Using $\E[1/(L_*+c)]=(c+1)\mathcal V_B/c$ from \eqref{eq:c} and retaining
the first two terms in \eqref{eq:curvature} yields
\[
 R_\delta\ge \mathcal V_B(1-\|o\|^2)+\min(u_1,u_2)b_c G(P').
\]
Letting $\delta$ decrease to zero proves \eqref{eq:centerradius}.

For any admissible $Q$ use \eqref{eq:sepradius} with $a=\theta(Q)$.
For arbitrarily small $\delta>0$ there is an admissible $R$ such
that $P_0=tQ+(1-t)R$ has mean of norm at most $s+\delta$.
Consequently $tG(Q)\le G(P_0)\lesssim_B\eps+(s+\delta)^2$, giving
$\sup_Q G(Q)\lesssim_B A_K(\eps)$. Polarization in degrees one
and two as in Section~\ref{sec:record} gives all seven upper
bounds. For $Q$ supported on cell $i$ use $\pi_i^\circ$ in place
of $t$. By \eqref{eq:diff},
\[
 \left|\int (b_1-\omega_1)\,dQ\right|
   =|G(Q)-3D_1(Q)|\le2G(Q)\lesssim_B\eps/\pi_i^\circ.
\]
Taking point masses or conditioning on measurable subsets of the
cell proves the local upper bound.

\smallskip\noindent
\emph{Lower bound.}
The following construction works at every $B>1$, with $m=\lceil B\rceil$.
Choose a unit vector $u$ with
$d/(s+h(-u))\ge C_K(s)/2$, where $d=h(u)+h(-u)$.
Put $F=\{x:\ip{u}{z(x)}+h(-u)>d/2\}$ and $A=A_K(\eps)$.
The definition of the two supports gives admissible laws on
both $F$ and $F^c$. The score in the definition of $F$ is
nonnegative almost surely. Hence $H=Au/(32d)$ satisfies
\[
 \|H\|\le s/16,\qquad
 \ip{H}{\theta(P)}\ge AP(F)/64-\eps/16.
\]
Add $H$ to the reference estimate on the scheduled $m$ branch
and project onto $K$. Put $\beta=2c/(m+c)$ and
$\xi=w\beta A/64$. The change in overall risk is at most
\[
 w\big(\|H\|^2-\beta\ip{H}{\theta(P)}\big)
                         \le\eps/4-\xi P(F).
\]
On that branch, if $Y_1\in F$, replace $m$ with probability
$\xi$, choosing $m-1$ and $m+1$ in proportions $3/4$ and $1/4$,
and report zero on replacements. The expected length cannot increase
and the extra risk is at most $w\xi P(F)$ by coupling. Under a law
supported on $F$ the probability of length $m$ drops by $w\xi$,
giving the bound for $\lambda$.

To see both testing gaps fix admissible laws $Q_F,Q_{F^c}$ on the
two classes and write $f(t)$ for the rejection probability under
$(Q_F+tQ_{F^c})/(1+t)$. For $b\in\{1/64,1/8\}$ maximize
\[
 J_b(f)=2^{m+1}f(1)
 -\tfrac18(1+1/64)^{m+1} f(1/64)-b\,65^{m+1} f(64)
\]
over tests on each record. On a class sequence of length $n$
with $k$ visits to $F^c$, the conditional observations and seed
contribute a common nonnegative measure. Its coefficient, with
$j=m+1-n\in\{0,1,2\}$, is
\[
             2^j-\tfrac18(1+1/64)^j64^{-k}-b\,65^j64^k.
\]
This is nonpositive for $k\ge1$. Denote its value at $k=0$ by
$R_j$. Rejecting exactly on positive coefficients attains the
maximum. All paths entirely in $F$ meet the first-draw condition.
Thus the reference maximum minus the modified maximum is
\[
             w\xi\big((R_1)_+-\tfrac34(R_2)_+-\tfrac14(R_0)_+\big).
\]
The bracket is at least $1/2$ for $b=1/64$ and equals $-3/16$
for $b=1/8$. Transferring a test with uniform error $a$ changes
$J_b$ by at most $a$ times the sum of its absolute weights.
This proves both $\delta_2$ bounds and hence the remaining bounds
by Section~\ref{sub:metrics}.

For the local claim $m=2$. Use $A_i=\eps/\pi_i^\circ$ in place
of $A$ and cell $i$ in place of $F$. Giving a centered law weight
$1-s$ and cell $i$ weight $s$ shows $\pi_i^\circ\ge s$.
If $\pi_i^\circ\le1/2$,
\eqref{eq:sepradius} fails for $a=z_i$ and $v=2\pi_i^\circ$.
Use the violating $u$ and replace $d$ by
$\ip{u}{z_i}+h(-u)$. The same bounds on $H$ and risk hold since
the score equals $d$ on the cell. If $\pi_i^\circ>1/2$, take
$H=0$ since $A_i\le2\eps$. In either case the replacement
increases $b_1$ on the cell by $3w(w\beta A_i/64)/4$.
\end{proof}

For fixed $K$, linear order holds exactly when $-K\subseteq M K$
for some finite $M$. Indeed, boundedness of $C_K(s)$ as $s$ tends
to zero is equivalent to a uniform inequality
$h(u)\le M h(-u)$, which gives the inclusion by separation.
For a family of moving sets, order $\sqrt\eps$ holds exactly
when there are unit directions with $h(u)$ bounded below by a
positive constant and $h(-u)=O(\sqrt\eps)$.
Both statements follow directly from \eqref{eq:radius}.

\smallskip\noindent
\emph{Relation to convex symmetry.}
For a bounded closed convex set $L$ containing a ball about zero
write $\operatorname{sym}(0,L)=\sup\{\alpha\ge0:-\alpha L\subseteq L\}$,
using the symmetry function studied in finite dimension by
Belloni and Freund \cite{BF}. Let $K_s$ be the closed $s$-neighborhood
of $K$. For $s>0$ its support in a unit direction $u$ is $h(u)+s$.
Separation in the Hilbert space gives
\[
 \operatorname{sym}(0,K_s)^{-1}
 =\sup_{\|u\|=1}\frac{s+h(u)}{s+h(-u)}.
\]
The difference from $C_K(s)$ is at most one in absolute value:
the two fractions at $u$ differ by $(s-h(-u))/(s+h(-u))$.
Both suprema are at least one for $0<s\le1/2$. Thus the recovery
rate in Theorem~\ref{thm:radius} is also comparable to
$\eps/\operatorname{sym}(0,K_{\sqrt\eps})$.

\begin{cor}[A finite-dimensional dichotomy]\label{cor:twopowers}
At $1<B\le2$ a fixed spherical range in finite dimension,
even with infinitely many points, permits only two orders for
the experimental errors. They are $\eps$ when zero belongs to
the relative interior of $K$ and $\sqrt\eps$ otherwise.
\end{cor}
\begin{proof}
In the first case $K$ contains a relative ball around zero, so
$-K\subseteq M K$ for a finite $M$. In the second, a supporting
hyperplane at zero in the span of $K$ gives a unit normal $u$
with $h(-u)=0<h(u)$. Apply \eqref{eq:radius}.
\end{proof}

\subsection{Which rates can occur?}\label{sec:spectrum}
The formula has a converse. In particular, the finite list of
exponents at any fixed finite configuration does not extend to
compact subsets of an infinite-dimensional sphere.

\begin{theorem}[Classification of rates for $1<B\le2$]\label{thm:spectrum}
Up to positive constant factors the possible orders of each of
the seven worst experimental errors over fixed spherical images
are exactly
\begin{equation}\label{eq:spectrum}
   \eps F(\sqrt\eps),\qquad
   1\le F(s)\le 1/s,\quad F(s)\text{ nonincreasing},\quad
   sF(s)\text{ nondecreasing},\quad 0<s\le1/2.
\end{equation}
Each such order is realized simultaneously for all seven errors
by a single fixed countable compact image. The image can be used
with either class of laws.
\end{theorem}
\begin{proof}
Necessity follows from \eqref{eq:radius} with $F=C_K$.
For sufficiency take $s_n=2^{-n}$, $a_n=s_nF(s_n)$, $b_n=s_n$
for $n\ge1$. First suppose $sF(s)\to0$ as $s\downarrow0$.
In $\ell^2$ take the points $\pm e_0$ and
\begin{equation}\label{eq:comb}
  \pm\sqrt{1-a_n^2}\,e_0+a_ne_n,\qquad
  \pm\sqrt{1-b_n^2}\,e_0-b_ne_n\qquad(n\ge1).
\end{equation}
They have no accumulation points other than the two included
poles. Assign positive reference mass to each point in the
dominated model. In direction $e_n$ the two supports are $a_n,b_n$.
Choose $s/2<s_n\le s$ to get $C_K(s)\ge a_n/(s+s_n)\ge F(s)/3$.

Conversely $a_n/(s+b_n)\le F(s)$, using monotonicity of $F$
when $b_n\ge s$ and of $sF(s)$ otherwise. Write $u_i=\ip{u}{e_i}$.
The support $h(-u)$ dominates $|u_0|$, $b_n(u_n)_+$ and
$a_n(-u_n)_+$ for every $n$, by the two choices of sign.
Also
\[
 h(u)\le |u_0|+
          \sup_n\max\{a_n(u_n)_+,b_n(-u_n)_+\}.
\]
Since $a_n\ge b_n$ and $|u_n|\le1$, the last supremum is at most
$F(s)(s+h(-u))$. This proves $C_K(s)\le3F(s)$.
If the limit of $sF(s)$ at zero is positive, $F(s)\asymp1/s$.
The three points $\pm e_0,e_1$ suffice, using direction $e_1$.
\end{proof}

For each $1/2\le\alpha\le1$ take $F(s)=s^{2\alpha-2}$ to obtain
order $\eps^\alpha$. The same construction with $F(s)=1+\log(1/s)$
gives order $\eps\log(1/\eps)$. All distributions in these
examples have the same reference risk $\mathcal V_B$. Only the shape of the
range has changed.

\subsection{A criterion valid at every budget}
The linear case admits a common answer for the experiment, the
estimator and the pointwise gain. The closed convex hull $K$ is
the same as in Section~\ref{sec:radius}.

\begin{theorem}[When are all the bounds linear?]\label{thm:linear}
For any fixed $B>1$ and any spherical image as in
Section~\ref{sec:radius}, the following are equivalent.
\begin{enumerate}
\item $-K\subseteq M K$ for some finite $M\ge1$.
\item The worst case of at least one of the seven experimental
errors, even with the hull restriction, is $O(\eps)$.
\item All four suprema in Theorem~\ref{thm:rank}, with the closed
hull convention, are of order $\eps$.
\end{enumerate}
In fact the $O(\eps)$ bound on \emph{any one} of the individual
suprema in the table of Theorem~\ref{thm:rank} implies the first
condition. For $0<\eps\le1/4$ each supremum is at least
$k_B A_K(\eps)$ for some $k_B>0$. Under the first condition and
for $0<\eps\le1/16$, the corresponding upper bounds are
\[
 C_B(1+M)^j\eps,\qquad
 j=\begin{cases}
 m-1 & \text{for each experimental error},\\
 m   & \text{for squared deviation in the ball or hull},\\
 m+1 & \text{for gain or unrestricted squared deviation}.
 \end{cases}
\]
The experimental and gain bounds apply with or without the hull
restriction.
\end{theorem}
\begin{proof}
The construction in Theorem~\ref{thm:radius} already proves the
experimental lower bounds for every $B>1$. Keep $D_*$ for
estimation. With the same $A,F,\beta$ choose $Q$ supported on $F$.
We first obtain a projected estimate with risk at most $\mathcal V_B$ at $Q$
and at most $\mathcal V_B+\eps-\zeta P(F)$ at every $P$, where
$\zeta=\zeta_B A$ for a sufficiently small constant $\zeta_B>0$.

Indeed, if $A\ge(8+1/\beta)\eps$, apply the shift $H$ on the
scheduled $m$ branch. Since
$\ip{H}{\theta(Q)}\ge A/64-\eps/16\ge A/128$ and
$\|H\|^2\le\eps/256$, this shift cannot raise the risk at $Q$.
The general bound follows from the preceding risk calculation
with $\zeta_B\le w\beta/64$. Otherwise omit the shift, taking
$\zeta_B\le(8+1/\beta)^{-1}$ as well.

On either length, if $Y_1\in F$, replace the estimate by
$\theta(Q)$ with probability $\zeta/4$ using an independent coin.
This costs at most $\zeta P(F)$ since the squared loss is at most
four. At $Q$ the replacement has zero loss, so the gain is at
least $\zeta \mathcal V_B/4$. On the replacement event the contribution to
the expected squared deviation at $Q$ is exactly $\zeta \mathcal V_B/4$,
by the constant risk of the reference rule. Since the new output
lies in $K$, all the claimed lower bounds follow. Boundedness of
$A_K(\eps)/\eps$ implies the first condition by \eqref{eq:radius}.

For sufficiency, repeat the construction proving \eqref{eq:localH}
with $A=E$. For each test label mean $z_i$ choose an admissible
law with mean within $u$ of $-z_i/M$. This follows from the
inclusion and the description of $K$. Split that law into finitely
many components of image diameter at most $u$, with a possible
discarded mass of at most $u$, renormalizing the remainder.
The splitting is possible by the countable partition used above
and changes the mean by at most $2u$.
Give test label $i$ mass $\lambda=1/(2k(1+M))$ and its components
total mass $M\lambda$ in these proportions. Fill the remaining
half with the approximately centered law of \eqref{eq:contactH}.
The whole mean is $O(u)$ and all component means have squared
norm at least $1-u^2$. The normalized background (all labels
except the $k$ test labels) has variance bounded below by a
positive constant because it contains the approximately centered
half.

Use the Dirichlet prior with these weights multiplied by $c$.
Repeating the comparison leading to \eqref{eq:HilbX} with the
sharper component bound just obtained gives first two terms at most
$\eps+O_B(u^2)$ and cross term $O_B(u\sqrt{\mathcal X_0})$.
Thus $\mathcal X_0+\E_h D^\dagger=O_B(\eps+u^2)$ by absorption and the
same long-path bound. Apply \eqref{eq:HilbFace} with $h=\lambda$.
The proof of that inequality uses $k\lambda\le1/2$ and the
background variance bound, so the factor $\lambda^k$ is explicit.
For $k=r,m,m+1$, respectively, the bounds on $D_i$ ($i\le m$),
the short-path squared deviation and $D^\dagger$ on the test
face are therefore $O_B((1+M)^k(\eps+u^2))$. Polarize and let
$u$ tend to zero as in the proof of \eqref{eq:localH}.
Section~\ref{sec:record} converts these bounds to the stated
estimates, since the long-path probability is bounded by $D_m$
and its contribution to unrestricted squared deviation is
controlled by $D_m$ and $D^\dagger$.
\end{proof}

\subsection{Simultaneous rates beyond the first budget range}
Let $F$ satisfy \eqref{eq:spectrum}. Extend it to $(0,1]$ by
$F(s)=\max\{1,F(1/2)/(2s)\}$ for $s>1/2$.
Define
\[
  \Phi(x)=x F(\sqrt x),\qquad x_0=\eps,\qquad x_{j+1}=\Phi(x_j).
\]
Put $\Phi(0)=0$. On $(0,1]$, both $\Phi(x)$ and $\Phi(x)/\sqrt{x}$
are nondecreasing,
$x\le\Phi(x)\le\sqrt{x}$ and $\Phi(Cx)\le C\Phi(x)$ for $C\ge1$
when $Cx\le1$.

\begin{theorem}[Realization at all three lengths]\label{thm:iter}
For every such $F$ there is a single measurable map
$z:\mathbb N\to\ell^2$ with countable compact spherical image
for which, at every $B>1$, the minimax value, the four rows of
the table and the zero-excess conclusions of
Theorem~\ref{thm:rank} hold with $t_j$ replaced by $x_j$ and
with the closed hull convention. The same conclusions hold for
all laws and for the dominated model with positive reference
mass on every observation. Under the moment constraint the
order in the last row becomes
\[
                x_m+\min\{x_{m+1},\,R^2x_{m-1}^{\,1-2/q}\}.
\]
The comparison constants depend only on $F$ and $B$, uniformly
for $0<\eps\le1/4$, $2\le q\le\infty$ and $R\ge1$.
In particular for every $1/2\le\alpha\le1$ the three exponents
\[
                       \alpha^{m-1},\quad \alpha^m,\quad \alpha^{m+1}
\]
occur simultaneously. For any one of the three quantities at fixed
$B$, every pure power between the universal upper and lower orders
in Theorems~\ref{thm:hilbert} and~\ref{thm:linear} occurs.
\end{theorem}
\begin{proof}
In each construction enumerate the image by $\mathbb N$,
allowing repetitions, and assign reference mass $2^{-i-1}$ to
observation $i\ge0$. Thus every law is dominated and the
essential range is the whole compact image. Both constructions
contain the two poles $\pm e_0$, so Theorem~\ref{thm:hilbert}
gives minimaxity and the zero-excess assertions.

If $\lim_{s\downarrow0}sF(s)>0$, then $\Phi(x)\asymp_F\sqrt x$.
Use the poles together with
$\pm\sqrt{1-4^{-n}}\,e_0+2^{-n}e_n$, $n\ge1$.
The universal upper bounds apply since $x_j\asymp_{F,j}\eps^{2^{-j}}$.
For the lower bounds choose one positive observation on each of
the first $m+1$ axes. The contrasts $2^ne_n$ have inner product
one at the chosen observations, zero at the preceding ones and
nonnegative inner product everywhere. Thus the correction argument
below applies with $x_l^2\|v_l\|^2\lesssim_B x_{l-1}$ and zero
negative contribution.

Otherwise use \eqref{eq:comb} with $2n-1$ orthogonal copies of
each direction at level $n\ge1$. More precisely use $e_{i+1}$ for
$(n-1)^2\le i<n^2$, with the same $a_n,b_n$ and both signs on
$e_0$. Each level is finite and the distances to the poles tend
to zero, so the image is compact. The number of copies tends to
infinity independently of the budget.

For an upper bound on a polynomial of degree $k\in\{r,m,m+1\}$,
select $k$ observations. Include the poles and all four points
of each of their directions, repeating or adding directions to
make $k$ slots. Repeated observations may be represented by
extra labels of center weight zero with the same decomposition.
This gives a finite model of size bounded in terms of $B$.
In each slot write $a=a_n$, $b=b_n$. Put the points with
coordinate $-b$ and the poles in the base. Give each slot mass
$\lambda=1/(2k)$, divided as $\lambda a/(a+b)$ on the negative
side and $\lambda b/(a+b)$ on the positive side, sharing equally
between the two signs. Give each pole mass $1/4$. This represents
zero with every base weight bounded below in terms of $B$.
The positive side of each slot forms one group with $\beta_i=1$,
$\tau_j=\lambda b/(a+b)$, $d_j=a$, and group vector $a e_j$
where $e_j$ denotes the axis of that slot. The $e_0$ part is a convex
combination of the poles. Thus the upper hypotheses of
Theorem~\ref{thm:main} hold uniformly. At $s=\sqrt{x}$,
\[
 \min\{a\sqrt{x},x/\tau_j\}
 \lesssim_B x\,a/(s+b)\le xF(s).
\]
The first comparison uses $b\le a$, the second the two monotonicities
in \eqref{eq:spectrum}. The recursion on any $l$ groups is
therefore bounded by $C_B x_l$ (use monotonicity and
$\Phi(Cx)\le C\Phi(x)$, or the trivial bound one when $Cx>1$).
Thus \eqref{eq:output} controls $D_i$ ($i\le m$), the short-path
squared deviation and $D^\dagger$ by constants times
$x_r,x_m,x_{m+1}$, respectively, on the corresponding test faces.
The estimates may be ambient Hilbert vectors in each restriction,
as their orthogonal components contribute a nonnegative squared
norm in the posterior calculation. Polarize on the selected
observations and average as after \eqref{eq:HilbFace}. The bounds
on the full observation space now follow from
Section~\ref{sec:record}. In the moment bound the use of
H\"older's inequality raises a fixed constant to $1-2/q\in[0,1]$,
so the upper constants are uniform in $q$.

For the lower bounds first take $\eps$ sufficiently small that
all levels below have at least $m+1$ copies. This is possible
since $x_j\le\eps^{2^{-j}}$. Choose distinct axes $e_{j_l}$ at levels
with $\sqrt{x_{l-1}}/2<b_{n_l}\le\sqrt{x_{l-1}}$, for $1\le l\le m+1$.
Then $a_{n_l}\ge\sqrt{x_{l-1}}F(\sqrt{x_{l-1}})/2$. Specify one
observation on the positive side at each step. The vector $v_l=e_{j_l}/a_{n_l}$
has inner product one there, zero on every preceding point and
at least $-b_{n_l}/a_{n_l}$ everywhere. Consequently
\[
 x_l^2\|v_l\|^2\le4x_{l-1},\qquad
             x_l b_{n_l}/a_{n_l}\le 2x_{l-1}.
\]
Use the prefix corrections of \eqref{eq:correction} with $x_l$
and $v_l$. Conditional on the preceding prefix the cross term
at step $l$ is $-2a_l'(l-1+c)\ip{v_l}{\theta}/(m+c)$,
where $a_l'=\lambda_0\gamma^l x_l$. Its upper bound uses
$\ip{v_l}{\theta}\ge P\{\text{specified observation at }l\}-b_{n_l}/a_{n_l}$.
The last two displayed inequalities therefore give
\eqref{eq:cost} with fixed larger constants on its positive terms.
The same absorption gives \eqref{eq:gain} with a possibly smaller
$\kappa>0$. No strict increase is needed in these steps.
Project onto the closed hull and apply the constructions of
Section~\ref{sec:lower} first to the prefix of length $r$, then to
those of lengths $m$ and $m+1$. The witnessing laws use just the
two poles and the chosen observations. Under the uniform law on
these labels every required word has probability bounded below
in terms of $B$. This reasoning also applies to the first
construction, with the contrasts given there.

For the moment lower bound use \eqref{eq:amp} with
$a_-=x_r$ and $a_+=x_{m+1}$. All other outputs have norms
at most $1-\delta_B$ after reducing the correction constants.
The amplitude coefficient $b_1$ can be chosen uniformly in $q$
by taking $(1-\delta_B)^2+b_1^2\le1$, which implies
$(1-\delta_B)^q+b_1^q\le1$ for all finite $q\ge2$ and $b_1\le1$
at infinity. The long replacement matching the word contributes
at least a constant
times $\min(x_{m+1},R^2x_r^{1-2/q})$ to the squared deviation,
and the hull construction supplies $x_m$. For $\eps$ outside the
small range, monotonicity of the suprema and the bounded
construction at a fixed small allowance suffice, since every
$x_j\le1$ and the moment expression is at most two.

Finally $F(s)=s^{2\alpha-2}$ gives $x_j=\eps^{\alpha^j}$ for
sufficiently small $\eps$ at any fixed $j$. The same orders hold
up to $\eps=1/4$ by changing constants. As $\alpha$ ranges from
$1/2$ to $1$, $\alpha^j$ covers $[2^{-j},1]$.
\end{proof}

\section{Scope and further questions}\label{sec:end}
The three thresholds distinguish what the investigator can change
before the last observation, after it, and in the risk averaged
against an additional draw. The rates specify worst possible orders.
They do not identify the sharp leading constants. An investigator
who always follows the reference rule incurs zero discrepancy
even when the allowed excess is positive.

Three distinctions delimit the results. First, the face in
Theorem~\ref{thm:rank} determines exponents for every fixed finite
spherical range. Uniform constants in a moving family require
more information. For $1<B\le2$ Theorem~\ref{thm:radius} gives
that information for the experiment alone. At larger budgets a
single support ratio need not determine all three orders. For
example the compact sets consisting of $\pm e_0,e_1$ and of
$\pm e_0,e_1,e_2,e_3$ both have $C_K(s)=1/s$ for $0<s\le1$,
as witnessed by $e_1$. Their face codimensions are one and three,
respectively. For $2<B\le3$, for instance, the experimental orders
are $\sqrt\eps$ and $\eps^{1/4}$ by Theorem~\ref{thm:rank}.
A general formula for arbitrary moving ranges at larger budgets
remains open here.

Second, Theorem~\ref{thm:hilbert} is sharp over images with a given
radial deficit. A particular image can have smaller errors.
Finally, the simultaneous constraints in Corollaries~\ref{cor:many}
and~\ref{cor:rankmany} characterize recovery of the common
experiment. A sharp joint description of all attainable individual
risk improvements is a different problem.

\section*{Verification and reproducibility}
A Lean 4 development with mathlib v4.35.0 accompanies this paper.
The index in \texttt{anc/coverage.tsv} relates all eleven theorems,
six lemmas, five corollaries and two numbered remarks to formal
statements. It also covers fifteen further passages, including
the examples in Sections~\ref{sec:ordered} and~\ref{sec:boundary}.
The files in \texttt{anc/} include instructions for reconstructing
the sources and checking the proofs.

For the fixed finite case, \texttt{FreeRank.budget} chooses the
comparison constants before the observation space, model and
partition. The finite-configuration suprema over standard Borel
randomizations use seed spaces in Lean's base universe.
The declaration \texttt{Grade.Moving.switches} checks the three
regimes of the five-grade example near an integer budget.
The declaration \texttt{Several.exact\_iff} gives the criterion
for exact recovery with several targets.

The general Hilbert space result is in \texttt{Ray.theorem\_11\_1}.
The distribution function results are combined in
\texttt{Weighted.theorem\_12\_1}. For the last theorem,
\texttt{Spectrum.theorem\_13\_5} constructs a single image before
the budget is specified. These names omit the prefix \texttt{Paper03}.

The proofs in the text can be read independently of the formal
development. Some arguments differ. For instance, the testing
bounds in Section~\ref{sec:change} use two prior odds. The formal
development also uses direct comparisons of test probabilities.
The kernel checks the formal statements under their encoded
hypotheses. The correspondence with the text and the programs for
reconstructing and indexing the sources require separate checks.

\section*{Use of artificial intelligence}
The author made extensive use of OpenAI's ChatGPT and Codex
assistants to develop mathematical arguments, look for
counterexamples, search the literature, draft and revise the
manuscript, implement formal proofs in Lean and perform
computational checks. Automated checks cover the statements
encoded in the corresponding files. They do not establish priority
or constitute independent peer review.

\end{document}